\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[letterpaper,hmargin=1.08in,vmargin=1.05in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem,microtype,xcolor}
\definecolor{ink}{RGB}{22,58,96}
\definecolor{pine}{RGB}{0,91,87}
\usepackage[colorlinks,linkcolor=ink,citecolor=pine,urlcolor=ink,
  pdfauthor={Xuyang Peng},bookmarksnumbered,
  pdftitle={Birkhoff sections and quadratic orbit growth for three-dimensional Reeb flows}]{hyperref}
\usepackage{bookmark}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2.2em,itemsep=3pt,topsep=4pt}
\newtheorem{mainthm}{Theorem}

\newtheorem{maincor}[mainthm]{Corollary}
\newtheorem{thm}{Theorem}[section]
\newtheorem{prop}[thm]{Proposition}
\newtheorem{lem}[thm]{Lemma}
\newtheorem{cor}[thm]{Corollary}
\theoremstyle{definition}
\newtheorem{rem}[thm]{Remark}
\numberwithin{equation}{section}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\T}{\mathbb R/\mathbb Z}
\newcommand{\dif}{d}
\newcommand{\id}{\mathrm{id}}
\newcommand{\eps}{\varepsilon}
\newcommand{\vol}{\operatorname{vol}}
\newcommand{\res}{\operatorname{res}}
\newcommand{\PD}{\operatorname{PD}}
\newcommand{\supp}{\operatorname{supp}}

\newcommand{\inv}{\mathcal M}
\newcommand{\ech}{\operatorname{ECH}}
\newcommand{\linkp}[2]{\langle #1,#2\rangle}
\newcommand{\wt}{\widetilde}
\newcommand{\ol}{\overline}
\newcommand{\ax}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\title{Birkhoff sections and quadratic orbit growth\\for three-dimensional Reeb flows}
\author{Xuyang Peng}
\date{}
\begin{document}
\maketitle

\begin{abstract}
Every smooth Reeb flow on a closed connected three-manifold admits a Birkhoff section.
The section comes from a fibration transverse to the lifted flow up to the boundary
of the real oriented blow-up of a periodic link.
We show that the number of simple orbits of period at most $T$ is either eventually
two or bounded below by $cT^2$ for all large $T$. Every Legendrian knot has
infinitely many Reeb chords.
The proof uses embedded contact homology at two different scales.
A single nonzero $U$-map relation confines any invariant measure obstructing
a section to orbits of bounded period. We then increase the transverse area
near a finite weighted link approximating the measure. A comparison uniform in
the grading makes the resulting volume change incompatible with the ECH
volume theorem. The orbit count uses exactness of the return map on an annular cover.
\end{abstract}

\tableofcontents

\section{Introduction}\label{sec:intro}

Let $Y$ be a closed connected three-manifold and $\alpha$ a smooth contact form.
Orient $Y$ by $\alpha\wedge\dif\alpha$. Write $R$ for the Reeb vector field
and $\varphi^t$ for its flow, so
\[
                     \alpha(R)=1,\qquad \iota_R\dif\alpha=0 .
\]
A Birkhoff section gives a description of this flow, away from finitely
many periodic orbits, by an area-preserving surface map and a return time.
The existence problem concerns the flow of the given form $\alpha$.
Both the return map and the set of possible binding orbits can change
when one multiplies $\alpha$ by a positive function.

\subsection{Results}

We use the convention of Colin, Dehornoy and Rechtman \cite{CDR}.
A \emph{Birkhoff section} is an immersion of a compact connected surface
with boundary into $Y$. Its boundary components cover periodic orbits
whose union $K$ is called the binding. Its interior embeds in $Y\setminus K$
transversely to $R$, and every sufficiently long trajectory segment
in $Y\setminus K$ meets the interior, with a uniform length in flow time.
We orient the interior by $\dif\alpha$ and allow either sign for the
degree of a boundary component over its orbit.

Write $Y_K$ for the real oriented blow-up of $Y$ along $K$. This replaces
each knot by the circle bundle of positive rays in its normal bundle.
The lifted vector field $R_K$ restricts there to the linearized flow on
normal directions. Denote by $d\vartheta$ the angular form of integral one
on $\T$.

\begin{mainthm}\label{thm:main}
There is a nonempty finite link $K$ of simple Reeb orbits and a smooth
fibration $p:Y_K\to\T$ with connected fibers such that
\[
               (p^*d\vartheta)(R_K)>0\quad\text{on }Y_K .
\]
On every boundary torus $p$ is a submersion on each normal circle.
The blow-down of each fiber is a Birkhoff section.
\end{mainthm}

In particular the section is $\partial$-strong in the sense of
\cite[Definition~2.4]{CHR}. The traces of its boundary circles in the
normal direction bundles are embedded and transverse to the linearized flow.
Theorem~\ref{thm:main} proves \cite[Conjecture~4.24]{CDR} and answers
\cite[Question~8.2]{CGsurvey} with the convention of
\cite[Section~4.3]{CGsurvey}. An embedded global surface of section
would also require a single boundary curve of absolute degree one at
each binding orbit.

Let $N_\alpha(T)$ count geometrically distinct simple periodic Reeb orbits
of period at most $T$, with value $+\infty$ allowed. The period is the
action $\int_\gamma\alpha$.

\begin{mainthm}\label{thm:growth}
Exactly one of the following alternatives holds.
\begin{enumerate}
\item The flow has precisely two simple periodic orbits.
\item There exist $c>0$ and $T_0<\infty$ such that
      $N_\alpha(T)\ge cT^2$ for all $T\ge T_0$.
\end{enumerate}
\end{mainthm}

This proves the two-or-infinity statement for all closed connected
three-manifolds and the growth conjecture of Hryniewicz
\cite[Conjectures~1.6 and~1.7]{Albach}. The latter asks for a lower
limit of at least two for $\log N_\alpha(T)/\log T$ in the infinite case.
See also \cite[Questions~8.1--8.3]{CGsurvey} and
\cite[Conjecture~1]{Billiards}. In the first alternative both orbits are
irrationally elliptic and form the cores of a genus-one Heegaard splitting
by \cite[Theorem~1.2 and Corollary~1.3]{Two}. Hence the quadratic
alternative holds whenever $Y$ is neither $S^3$ nor a lens space.
This answers Cristofaro-Gardiner's Problem~3.46 in \cite[p.~164]{Kthree}.

A Reeb chord of a Legendrian knot is a positive-time segment of a Reeb
trajectory with both endpoints on the knot. We distinguish chords by
their parametrized segments, and call them geometrically distinct if
their images differ.

\begin{maincor}\label{cor:chords}
Every Legendrian knot in $(Y,\ker\alpha)$ has infinitely many Reeb
chords. If it has only finitely many geometrically distinct chords, then
it has at least two geometrically distinct chords, the flow has exactly
two simple periodic orbits, and $Y$ is a three-sphere or a lens space.
\end{maincor}

Indeed, Theorem~\ref{thm:main} supplies the hypothesis of
Colin, Hryniewicz and Rechtman \cite[Theorem~1.10]{CHR}.
Their theorem gives both chord conclusions and the orbit count in the
exceptional case. The topology follows from \cite{Two}. This answers
\cite[Question~1.14]{CHR}. The distinction between the two counts matters
when a chord can run extra laps around a periodic orbit.

\subsection{Background and approach}

The disk sections of Hofer, Wysocki and Zehnder \cite{HWZ} on strictly
convex energy surfaces in $\R^4$ provide an early instance of the
passage from existence of a section to a dichotomy for closed orbits.
For geodesic flows of closed orientable Riemannian surfaces,
Alves and Mazzucchelli \cite[Theorem~D]{AM} obtained Birkhoff sections
without a genericity hypothesis, using curve shortening and systems
of closed geodesics.

Colin, Dehornoy and Rechtman constructed supporting broken books for
nondegenerate contact forms in dimension three \cite[Theorem~1.1]{CDR}.
A broken binding component permits sectors of the foliation with
hyperbolic behavior. The task in passing to a section is to obtain a
single transverse page with bounded return times. Contreras and
Mazzucchelli proved existence under the Kupka--Smale hypothesis
\cite[Theorem~A]{CM}. Colin, Dehornoy, Hryniewicz and Rechtman obtained
$\partial$-strong sections under nondegeneracy and approximation of the
Liouville measure by periodic orbits, and on a $C^\infty$-open dense set
\cite[Theorem~1.1 and Corollary~1.2]{CDHR}. For results with prescribed
orbits and Legendrian links see \cite{CHR}. For related sufficient
conditions in the setting of stable Hamiltonian structures see \cite{CR}.

For a degenerate form there is a difficulty even with using sections
of nearby flows. The binding may change, and the angles of transversality
and the times needed to reach the pages may degenerate. We work instead
with the obstruction for the limiting flow. The criterion for a fixed
link comes from Schwartzman--Fried--Sullivan theory, in the form used
by Hryniewicz \cite{Hry} and in \cite[Appendix~A]{CDHR}. Failure for
\emph{every} link leads to a single invariant probability $\mu$ with
zero pairing against the first cohomology of every finite periodic
link complement. On an orbit removed from the complement, the pairing
uses the linearized rotation number.

Here are the two steps that exclude $\mu$. They use different features
of embedded contact homology (ECH).
\begin{enumerate}
\item \textit{A fixed action cutoff.}
Choose one nonzero $U$ operation below a finite cutoff $L$. If the
support of $\mu$ contains a point outside the union of the orbits of
period at most $L$, impose a point constraint near it on nondegenerate
approximations. Intersection positivity then gives a strictly positive
test on a set of positive measure. To integrate this test one must account
for both the motion of the ends and the possible escape of the
intersection classes in $H^1(Y;\R)$. We close finite return segments by
paths missing the projected curves and use a finite-dimensional argument
to remove the escaping part. This confines $\mu$ to orbits of period at
most $L$.
\item \textit{The volume asymptotic.}
We replace $\mu$ by a finite positive real cycle $Z$ of time mass one
and zero homology. A class with residues $Z$ then pairs arbitrarily
little with \emph{all} periodic probabilities, regardless of their
periods. The uniformity follows by interchanging the two cycles in a
symmetric intersection pairing. We insert extra transverse area at $Z$.
The first variation of volume tends to two, while the ECH spectral
numbers have small relative variation at every fixed grading in the
thin-tube limit. A radial change of coordinates gives an estimate
uniform in the grading that connects this limit to the volume theorem.
\end{enumerate}

The use of a point-constrained current at bounded action builds on
Cristofaro-Gardiner and Hutchings \cite[Lemma~3.1]{CGH} and
Cristofaro-Gardiner and Mazzucchelli \cite{CGM}. In particular, the
obstruction may have support in a continuum of periodic orbits, and we
need a statement about the measure of projected limits.
The spectral variation argument is related to Irie's use of ECH
derivatives in generic equidistribution \cite{Irie} and to Hutchings's
comparison of orbit intersection frequencies with contact volume
\cite[Theorem~1.10]{HutFreq}. In the latter work the comparison involves
an admissible symplectic surface and rigid rotations near its boundary.
Here we start with a real cycle and a cohomology class. The local
deformation must accommodate arbitrary linearized return maps, including
parabolic ones.

For the two-or-infinity problem, \cite[Theorem~1.2]{CDR} covers a
neighborhood of the nondegenerate Reeb fields. Cristofaro-Gardiner,
Hryniewicz, Hutchings and Liu proved the dichotomy assuming torsion of
$c_1(\ker\alpha)$, allowing degenerate forms \cite[Theorem~1.1]{Infinity}.
Albach obtained the quadratic growth exponent for reversible Finsler
two-spheres and a related annulus theorem \cite[Theorems~1.1 and~1.2]{Albach}.
On the tight three-sphere, Liu and Salom\~ao \cite[Corollary~7.3]{LS}
proved a quadratic lower bound for flows with a disk-like global
section under hypotheses on the binding germ, rotation and contact volume.
We use the exact return map on the page of Theorem~\ref{thm:main},
allowing the area form to degenerate at the boundary.
Our surface argument follows the use of marked mapping classes and
cyclic covers by Franks and Handel \cite{FH} and Le Calvez \cite{LC}.
Exactness supplies the intersection property upstairs. Tracking the
two ideal endpoints of a lift of a twisting curve allows us to count
different numerators as well as denominators after projection.
We give a closed-surface application in Section~\ref{sec:closed}.

\subsection{Organization}

Sections~\ref{sec:pair} and~\ref{sec:collision} develop the pairing
and its continuity. Sections~\ref{sec:current} and~\ref{sec:support}
prove the support statement at fixed action. Section~\ref{sec:finite}
constructs the finite cycle. Sections~\ref{sec:variation}--\ref{sec:limit}
give the spectral argument and complete the proof of
Theorem~\ref{thm:main}. Sections~\ref{sec:count} and~\ref{sec:return}
prove Theorem~\ref{thm:growth}.

\section{A common obstruction on orbit complements}\label{sec:pair}

Except where an integral lattice or a Floer group is specified, we use
real coefficients. Let $\inv_R$ be the compact convex space of invariant
Borel probabilities on $Y$ with its weak topology. A parametrized periodic
trajectory $P$ of period $T_P$ defines a cycle, a time measure of mass $T_P$,
and a homology class $[P]$. In pairings we use the cycle and its time measure
interchangeably. Write $\widehat P=P/T_P$ for the normalized cycle or
probability. A multiple cover has its full period in this convention.
A link always has distinct simple components.

\subsection{The pairing at a deleted orbit}

Fix a finite periodic link $K$. In a positive normal framing of a component
$P$ use coordinates $(t,z)$ with $t\in\R/T_P\Z$ equal to flow time on
the core and $z\in\C$. Put $\theta=\arg z/(2\pi)$, so the positive
meridian has integral one against $d\theta$. Each $u\in H^1(Y\setminus K)$
has a closed representative $\zeta$ of the form
\begin{equation}\label{eq:standard}
                  a_P\,dt+b_P\,d\theta
\end{equation}
near every component. Indeed, after matching both periods on a punctured
tube, subtract the differential of a cut-off primitive of the difference.
The coefficient $b_P=\res_P u$ is the residue. Such a representative
extends smoothly to $Y_K$, whose interior is homotopy equivalent to $Y_K$.

For $\nu\in\inv_R$ take an invariant lift $\wt\nu$ to $Y_K$ and set
\begin{equation}\label{eq:pair}
                  \linkp{u}{\nu}=\int_{Y_K}\zeta(R_K)\,d\wt\nu .
\end{equation}
A lift can be obtained by time averaging any probability projecting to
$\nu$. The field on the real blow-up is smooth, as one sees by writing
the normal equation in polar coordinates and using the vanishing of
the normal velocity on the core. On the boundary it is the equation
of the linearized flow on directions.

Let $\rho_P$ be the translation number of the direction return map,
with lift given by the linearized path in the chosen framing, divided
by $T_P$. Thus $\rho_P$ is in turns per unit time. On the boundary torus
over $P$, the time coordinate advances at unit speed and
\begin{equation}\label{eq:self}
                      \linkp{u}{\widehat P}=a_P+b_P\rho_P .
\end{equation}
Indeed the angular displacement in $m$ circuits differs from $mT_P\rho_P$
by at most one turn, by the elementary translation number bound for
an increasing lift of a circle homeomorphism. Starting phases can also
be changed by a segment of bounded duration. Dividing by time gives the
same mean for every invariant lift over $P$.

Off the boundary the lift is unique. An exact form integrates to zero
against every invariant measure on the compact blow-up. Consequently
\eqref{eq:pair} is independent of all choices, works for any representative
smooth on the blow-up, and extends linearly to finite signed invariant
measures. It is continuous on $\inv_R$, since any subsequential limit of
lifts is an invariant lift of the limiting measure. Enlarging the link
and restricting the class leaves the pairing unchanged. For classes
from $Y$ it is the pairing with ordinary asymptotic homology.

\subsection{Reciprocity}

The exact sequence of the pair $(Y,Y\setminus K)$ and the Thom
isomorphism give
\begin{equation}\label{eq:thom}
 0\longrightarrow H^1(Y)\longrightarrow H^1(Y\setminus K)
 \xrightarrow{\ \res\ }\R^K
 \xrightarrow{\ b\mapsto\PD[\sum b_P P]\ }H^2(Y).
\end{equation}
We index $\R^K$ by the components. For any null-homologous real cycle
$Z=\sum b_P P$ let $u_Z$ denote \emph{any} class with these residues.
If $Z'$ is another such cycle, the following identity includes the
case of common components.
\begin{equation}\label{eq:reciprocity}
                         \linkp{u_Z}{Z'}=\linkp{u_{Z'}}{Z}.
\end{equation}
To see this, take standard representatives for the two classes on the
complement of the union, allowing zero residues. Integrate their wedge
product over the boundary of the exterior. Stokes' theorem gives
$\sum_P T_P(a_P b'_P-a'_P b_P)=0$. The other terms in the pairings
are $T_P b_P b'_P\rho_P$ on both sides. In particular the ambiguity
by ordinary cohomology in \eqref{eq:thom} disappears in this calculation.

\begin{prop}\label{prop:obstruction}
If Theorem~\ref{thm:main} fails, there exists a single $\mu\in\inv_R$
such that
\begin{equation}\label{eq:zero}
         \linkp{u}{\mu}=0
  \qquad\text{for every finite periodic link }K
         \text{ and every }u\in H^1(Y\setminus K).
\end{equation}
The empty link is allowed.
\end{prop}

\begin{proof}
If the zero sets of the pairings have empty intersection, compactness
gives a finite collection already having this property. The joint image
of $\inv_R$ is a compact convex set missing the origin. Strict separation,
followed by restriction to the complement of the union of the links,
gives one class pairing strictly positively with every probability.
There is a uniform margin by continuity. We may therefore approximate
the class by a rational one, using the boundedness of the pairings on
a basis. Components of zero residue can be restored by
\eqref{eq:thom}, preserving positivity. At least one component remains.
Indeed, for a smooth closed one-form $\omega$ on $Y$,
\[
       \int_Y\omega(R)\,\alpha\wedge\dif\alpha
        =\int_Y\omega\wedge\dif\alpha=0 .
\]
The contact volume, normalized to mass one, is invariant.

Multiply by a positive scalar to obtain a primitive integral class and
take a standard representative $\zeta$ on the resulting $Y_K$.
Write $\Phi^s$ for the lifted flow. For sufficiently large $A$ the form
\[
                      \zeta_A=\frac1A\int_0^A(\Phi^s)^*\zeta\,ds
\]
is strictly positive on $R_K$ everywhere. Otherwise a sequence of
occupation probabilities on segments of length tending to infinity
would have an invariant limit pairing nonpositively with the class.
The average is cohomologous to $\zeta$. On a boundary torus the flow
has the form $(t,\theta)\mapsto(t+s,\Theta_s(t,\theta))$ with
$\partial_\theta\Theta_s>0$. Thus $\zeta_A(\partial_\theta)$ retains
the strict sign of the residue there.

Integration modulo $\Z$ gives a submersion $p$ to the circle, also a
submersion on the boundary. The field $R_K/\zeta_A(R_K)$ trivializes it
over intervals. The total space is connected, so the monodromy acts
transitively on the fiber components. If there were $m$ components the
image of $\pi_1(Y_K)$ in $\Z$ would be $m\Z$. Primitivity gives $m=1$.
The minimum of $\zeta_A(R_K)$ bounds the time to the next page of a
given phase.

The nonzero angular coefficient shows that a boundary curve of the
fiber projects immersively onto the core, hence by a covering. An
inward tangent to the fiber transverse to this curve can be chosen
with nonzero radial derivative. After blow-down it supplies a nonzero
normal vector, proving immersion there. The inward trace is the
original curve on the boundary torus. Using outward vectors as in
\cite[Definition~2.4]{CHR} applies the antipodal map, which commutes
with the linearized direction flow. Thus the section has all the
claimed properties.
\end{proof}

\section{Continuity when periodic trajectories coalesce}\label{sec:collision}

We need continuity with both arguments moving. We will apply it once
with varying contact forms and once with the original flow and test
probabilities of unrestricted period. The following statement only uses
nonsingularity of the fields. In the varying-field case, brackets use
the field under consideration.

\begin{lem}\label{lem:collision}
Suppose $R_n\to R$ smoothly. Let $Z_n=\sum_{\ell=1}^m c_\ell P_{\ell,n}$
be cycles with fixed real coefficients on periodic trajectories of $R_n$.
Assume that the based trajectories converge with their periods to
$R$-trajectories $P_\ell$, allowing iterates and coincidences.
Put $Z=\sum_\ell c_\ell P_\ell$ and suppose $[Z]=0$.
Let $K$ contain all the distinct limiting knots, including those
whose total coefficient is zero, and let $\zeta$ be standard near them
with residues $Z$ and zero residue at any extra component.
For all large $n$ there are representatives $\zeta_n$ with residues
$Z_n$, smooth up to the corresponding direction boundaries, such that
\begin{enumerate}
\item $\zeta_n\to\zeta$ smoothly on compact sets off $K$ and their
      contractions with the fields are uniformly bounded,
\item whenever $\nu_n\in\inv_{R_n}$ converge weakly to $\nu$,
\begin{equation}\label{eq:collide}
              \linkp{[\zeta_n]}{\nu_n}\longrightarrow
              \linkp{[\zeta]}{\nu}.
\end{equation}
\end{enumerate}
\end{lem}

\begin{proof}
After rescaling their parameter intervals to a common circle, close
loops are homotopic. In particular $[Z_n]=0$ eventually. Near a limit
knot of period $T$ use the coordinates of \eqref{eq:standard} in a tube
with $dt(R_n)>0$. The nearby trajectories have a finite collection of
strands $z_j(t)$ with smooth local convergence to zero. The strands
are permuted when $t$ goes around the knot. Give each strand the
coefficient $b_j$ of its trajectory, repeating labels for multiple
covers. Thus $\sum_j b_j=b$ is the limiting residue.

In the inner tube replace $b\,d\theta$ by
\begin{equation}\label{eq:strand}
                   \sum_j b_j\,\frac{d\arg(z-z_j(t))}{2\pi}.
\end{equation}
On a fixed transition annulus the change is the differential of the
single-valued function
$\sum_j b_j\arg(1-z_j(t)/z)/(2\pi)$, with the small branch of argument.
Cut off this primitive to obtain $\zeta_n$. Formula~\eqref{eq:strand}
gives the required residues, including the sum of the coefficients
of repeated strands, and extends smoothly to the normal direction
bundle at each moving knot.

Write the flow equation with independent variable $t$ as
$dz/dt=F_n(t,z)$. For a single strand put $w=z-z_j(t)$ and $e=w/|w|$.
The angular velocity in flow time is
\begin{equation}\label{eq:direction}
 \frac{dt(R_n)}{2\pi}
 \operatorname{Im}\left(
  \bar e\int_0^1 D_z F_n(t,z_j(t)+v w)[e]\,dv\right).
\end{equation}
The derivative is real linear. The expression extends to $w=0$ with
the direction $e$ retained. This gives the uniform bound, even for
strands whose separation tends to zero.

To verify the limit of its integral, consider the strands of one
trajectory at a time. Lift the test probability in the tube by choosing
a strand over the current time coordinate with uniform counting
probability. Include the direction from that strand to the test point.
At coincidence use an invariant direction lift over the moving orbit,
which exists by averaging. Equivalently, if a positive part of the
test measure is on that orbit, one can average its lift with the
cyclically permuted strand labels included. The marginal on labels
remains uniform. These lifted measures are locally invariant until exit
from the tube. The test point follows $R_n$, the chosen strand is
continued at the time coordinate of the test point, and the direction
evolves by \eqref{eq:direction}. Continuation of strands is a bijection.

Forget the labels and pass to a subsequential weak limit locally in
$(t,z,e)$. It projects to $\nu$ there. The velocity in the direction
coordinate converges uniformly on compact subtubes, independently of
the label, to the expression with $F$ and the zero strand. Testing local
invariance on derivatives of compactly supported functions shows that
the limit is locally invariant for this smooth limiting equation.
Off $z=0$ it is concentrated on $e=z/|z|$. The set $z=0$ is itself
invariant in both time directions, and the restricted measure there
is invariant for the normal linearized flow. Its mean angular velocity
per unit mass is $\rho_P$ by \eqref{eq:self}.

Integrate \eqref{eq:direction} with a cutoff equal to one near the core
and supported in the inner tube. This identifies every subsequential
limit, including the contribution on the core. Multiply the average
over labels by their number and coefficient and sum over the
trajectories. The remaining integrands converge smoothly. This proves
\eqref{eq:collide}, also when signed residues cancel in the limit.
\end{proof}

\begin{cor}\label{cor:equicont}
Suppose that $P_j\to P$ with periods for the fixed field $R$.
For all large $j$ there are classes $w_j$ of residues $P_j-P$ with
\[
            \sup_{\nu\in\inv_R}|\linkp{w_j}{\nu}|\longrightarrow0 .
\]
\end{cor}
\begin{proof}
Use Lemma~\ref{lem:collision} with limiting representative zero.
A sequence violating uniformity has a weakly convergent subsequence.
\end{proof}

\section{Point constraints at a fixed action cutoff}\label{sec:current}

\subsection{ECH input}

We recall the properties of embedded contact homology that we use.
Write $\xi=\ker\alpha$. Choose $\Gamma\in H_1(Y;\Z)$ such that
$c_1(\xi)+2\PD(\Gamma)$ is torsion. This is possible since an oriented
three-manifold is parallelizable and $c_1(\xi)$ reduces to zero modulo
two. By the proof of \cite[Corollary~2.2]{CGH}, there are nonzero
homogeneous classes
\[
 \sigma_k\in\ech(Y,\xi,\Gamma;\Z/2),\qquad U\sigma_{k+1}=\sigma_k,
 \qquad k\ge1 .
\]
With a choice of integer grading, $I(\sigma_k)=2k+\mathrm{const}$.
For a contact form $\lambda$ defining the same cooriented $\xi$, denote
the spectral number of $\sigma$ by $c_\sigma(\lambda)$. We use the
following facts.

\begin{enumerate}
\item For nondegenerate $\lambda$, a representative cycle can be taken
with all generators of action below any strict upper bound for
$c_\sigma(\lambda)$. For a generic adapted almost complex structure and
a generic point outside the periodic orbits, the chain map inducing $U$
counts holomorphic currents through the point at height zero.
The difference of the input and output orbit sets is the oriented
end cycle of the current. See \cite[Sections~2.4--2.6]{CGH},
\cite[Section~3.1]{CDR} and \cite{Hut}.
\item Spectral numbers are continuous, homogeneous under constant
rescaling and monotone under pointwise increase of the conformal factor,
including for degenerate forms \cite[Section~2.5]{CGH}. The volume
theorem of Cristofaro-Gardiner, Hutchings and Ramos
\cite[Theorem~1.3]{CGHR} gives
\begin{equation}\label{eq:weyl}
        \lim_{k\to\infty}\frac{c_{\sigma_k}(\lambda)^2}{I(\sigma_k)}
              =\vol(\lambda):=\int_Y\lambda\wedge\dif\lambda .
\end{equation}
\end{enumerate}
The first part of the proof uses just the relation $U\sigma_2=\sigma_1$.
We will return to the whole sequence in Section~\ref{sec:limit}.

Fix $L>c_{\sigma_2}(\alpha)$. Let
\[
  \mathcal P_L=\{(x,T)\in Y\times(0,L]:\varphi^T x=x\},
     \qquad P_L=\operatorname{pr}_Y\mathcal P_L .
\]
Flow boxes and compactness give a positive lower period bound, uniform
also for all sufficiently close fields. Thus $\mathcal P_L$ and $P_L$
are compact. We will prove the following proposition in the next section.

\begin{prop}\label{prop:support}
Every invariant probability satisfying \eqref{eq:zero} is supported on $P_L$.
\end{prop}

\subsection{Choosing approximations}\label{sec:approx}

Suppose to the contrary that $p\in\supp\mu\setminus P_L$.
Choose a countable dense family in $\mathcal P_L$. Keeping the period
in this parameter space will allow the limit of a sequence of simple
orbits to be an iterate.

There are smooth nondegenerate contact forms $\alpha_n\to\alpha$ in
$C^\infty$ defining $\xi$ such that each member of the family is the
limit, with period, of trajectories of $R_n=R_{\alpha_n}$ as $n\to\infty$.
In fact, for the first $n$ members use \cite[Lemma~3.1]{Irie} to make the
underlying distinct simple knots nondegenerate while retaining them.
Along each retained knot the field converges to $R$, so the periods
and parametrizations can be made as close as desired. Continue these
simple orbits under a further sufficiently small perturbation to a
nondegenerate form. Take the requested multiples and choose starting
points close to the specified ones. We can require errors less than
$1/n$ in starting point and period for this finite list. Smooth convergence
of the parametrizations on bounded intervals follows from the flow equation.
Write $\varphi_n^t$ for the flows.

In $\R_s\times Y$ choose generic adapted $J_n$ converging smoothly to
an adapted $J$. Thus $J_n$ is translation invariant,
$J_n\partial_s=R_n$, and $J_n|_\xi$ is compatible with
$\dif\alpha_n|_\xi$. Choose generic points $p_n\to p$ off the periodic
orbits of $R_n$. For large $n$ we have $c_{\sigma_2}(\alpha_n)<L$.
Apply the point-constrained chain map to a representative of $\sigma_2$
below $L$. Since the result represents $\sigma_1\ne0$, there is a
contributing current $C_n$ through $(0,p_n)$ whose positive ends have
total action less than $L$.

Let $Z_n$ be the positive end cycle minus the negative end cycle, with
multiplicities. It is null-homologous. The negative ends have total action
at most the positive action. The period lower bound controls the number
of ends counted with covering multiplicity. Pass to a subsequence on
which all the end trajectories converge with periods, choosing origins
on them. Let $Z$ be the limiting difference and $K$ the union of
\emph{all} limiting knots. Thus $K\subset P_L$, and $[Z]=0$ by homotopy
of close loops. We retain in $K$ also the knots at which the two sides
cancel.

\subsection{Local limits of translates}

We use currents with their positive integer multiplicities, and write
$|C|$ for the support of a current $C$. For every nonnegative
$f\in C^\infty_c(\R)$,
\begin{equation}\label{eq:twoareas}
  \int_{C_n}\dif\alpha_n\le L,\qquad
  \int_{C_n} f(s)\,ds\wedge\alpha_n\le L\int_\R f(s)\,ds .
\end{equation}
The two densities are nonnegative on $J_n$-complex lines. The first
integral is the action difference. For the second, apply Stokes to
$F(s)\alpha_n$ with $F(s)=\int_{-\infty}^s f(r)\,dr$ and drop the
nonnegative term involving $F\,\dif\alpha_n$. Both estimates hold for
every translate, with the same constants.

\begin{lem}\label{lem:local}
From every sequence of height translates of $C_n$ one can extract a
subsequence converging locally as currents to a $J$-holomorphic cycle,
possibly empty, with positive integer multiplicities and locally converging
supports. The limit satisfies \eqref{eq:twoareas} with $\alpha$ in place
of $\alpha_n$. If the limit contains an open piece of the cylinder over
a trajectory, the trajectory is periodic of period at most $L$.
\end{lem}

\begin{proof}
On each fixed slab the calibration $\Omega_n=\dif(e^s\alpha_n)$ in its
compatible metric $\Omega_n(\cdot,J_n\cdot)$ gives a uniform area
bound by \eqref{eq:twoareas}. These metrics converge smoothly on compact
sets. The local integral-current compactness theorem gives a boundaryless
locally integral limit after diagonal extraction. One can apply the
compact version on enlarging slabs, taking cuts with bounded slice mass
in a slightly larger slab by coarea.

For a nonnegative smooth compactly supported cutoff $\chi$, the masses
tested against $\chi$ in the varying metrics converge to the value of
the limiting current on $\chi\Omega$, where $\Omega=\dif(e^s\alpha)$.
The same is true in the limiting metric by uniform equivalence with
factor tending to one. Lower semicontinuity bounds the limiting
current's mass from above by this value, while the comass bound gives
the reverse inequality. This proves calibration and local mass
convergence. The interior monotonicity estimate on small balls is
uniform on compact subsets. Consequently no support points can persist
a positive distance from the limit support there. Conversely, current
convergence approximates every point of that support. The bounds
\eqref{eq:twoareas} pass to the limit by testing on compact sets and
exhausting in the first bound.

For clarity, the regularity used here is local. By the two-dimensional
semicalibrated current theorem in \cite[Theorem~4.13]{DW}, the singular
set is discrete and there are finitely many branches at each singularity.
The regular part is $J$-holomorphic. The local normalization and removable
singularity argument of \cite[proof of Lemma~5.5]{DW} complete each
punctured branch, using finite area in a neighborhood. This gives the
asserted cycle description. Compare the compactness argument in
\cite[Proposition~3.2]{CGH}.

If a branch coincides locally with a trajectory cylinder, it contains
the whole parametrized cylinder in its support in the following sense.
The set of parameters where there is local coincidence is open.
At a limit parameter the local branch description and isolated
intersection theorem force coincidence again. Thus every embedded
compact rectangle of the cylinder is covered with multiplicity at
least one. An injective trajectory segment of length greater than $L$
would violate the second estimate of \eqref{eq:twoareas} on such a
rectangle. This excludes a nonperiodic trajectory and a least period
greater than $L$.
\end{proof}

In particular, a limit meeting $\R\times(Y\setminus P_L)$ has positive
$\dif\alpha$-area. Otherwise the tangent planes on the regular part
would lie in $\operatorname{span}(\partial_s,R)$ and there would be
a common open piece with a trajectory cylinder through that open set.

\subsection{The projected limit}

Let $A_n$ be the closure of the projection of $|C_n|$ to $Y$.
Its additional points lie on end knots, by asymptotic convergence.
Pass to a Hausdorff limit $A$ in $Y$. We need both a null-set assertion
about $A$ and a positive local intersection assertion near $p$.

\begin{lem}\label{lem:shadow}
For any $R$-invariant probability $\nu$ one has $\nu(A\setminus P_L)=0$.
\end{lem}

\begin{proof}
Fix a compact neighborhood $D$ contained in $Y\setminus P_L$.
There are $M<\infty$ and $e>0$ such that every point of $|C_n|$ over $D$
at height $s_0$ costs at least $e$ in $\dif\alpha_n$-area on
$[s_0-M,s_0+M]\times Y$, for all sufficiently large $n$.
Indeed, failure gives points with windows growing to infinity and
area tending to zero. Translate the points to height zero and apply
Lemma~\ref{lem:local}. The limit meets $\{0\}\times D$ and has zero
$\dif\alpha$-area, a contradiction.

Choose a maximal disjoint family of these windows. Its cardinality
is at most $L/e$, and doubling the radii covers all heights at which
the support meets $\R\times D$. Translate to the centers of this
finite list and pass to simultaneous limits, making the list length
constant on a subsequence. The end knots miss $D$ eventually. It
follows that $A\cap\operatorname{int}D$ is contained in the union of
the projections of these finitely many limit cycles restricted to
$[-2M,2M]\times D$.

A sufficiently short embedded compact trajectory segment in
$\operatorname{int}D$ meets this union in finitely many points.
Indeed its cylinder inside a slightly enlarged rectangle has only
isolated intersections with each limit cycle, by positivity of
intersections in real dimension four and Lemma~\ref{lem:local}.
There can be no accumulation in the original compact rectangle.
A countable cover by such neighborhoods shows that every orbit outside
$P_L$ spends zero time in $A$. Integrate its indicator over a unit
time interval and use invariance and Fubini's theorem.
\end{proof}

\begin{lem}\label{lem:cross}
Fix $\Delta>0$ smaller than a common positive lower bound on periods.
There is an open neighborhood $W$ of $\varphi^{-\Delta/2}p$, with
$\ol W\cap P_L=\varnothing$, such that, for every sufficiently large
$n$, the cylinder over every $R_n$-segment of duration $\Delta$
starting in $W$ has a positive intersection with $C_n$ in the
interior of the segment.
\end{lem}

\begin{proof}
Suppose the assertion fails. Then there are indices $n_j\to\infty$
and points $x_j\to\varphi^{-\Delta/2}p$ for which the indicated open
segment cylinders have no positive intersection with $C_{n_j}$.
Apply Lemma~\ref{lem:local} to this subsequence, without translating,
and pass to a local limit. It contains $(0,p)$ since $p_{n_j}\to p$.
As $p\notin P_L$, the intersection there with the cylinder over
the centered segment is isolated, with positive local intersection
number. The nearby segments miss the end knots for large $j$, so their
cylinders cannot share a branch with $C_{n_j}$.

In product coordinates on a small neighborhood of the limiting
intersection, write the cylinder
disk as the zero section in $B^2\times B^2$. Choose the first disk
with no intersection on its boundary, then take the normal disk small
enough that the limit support avoids a collar of
$\partial B^2\times B^2$. The moving coordinates straightening the
nearby disks converge smoothly and the same avoidance holds by support
convergence. Pull back a smooth area form of integral one supported
in the interior of the normal disk, with a cutoff in the first disk
equal to one away from the collar. Its integral over the current
computes the intersection number, by the degree of the normal
projection relative to the boundary. These integrals converge, since
the test forms converge smoothly with compact support and masses are
locally bounded. The limit is positive. This contradicts disjointness.
Shrink $W$ so that the segments remain away from $P_L$ for the limiting
flow. Invariance and the choice of $p$ imply $\mu(W)>0$.
\end{proof}

\section{Support on short periodic orbits}\label{sec:support}

We now convert the two geometric conclusions into inequalities for
cohomology classes. The end data determine the residues of these
classes, leaving a term in $H^1(Y)$ which can depend on $n$.

\subsection{Testing the intersection class on closed orbits}

Let $K_n$ be the union of the end knots of $C_n$. Projection to
$Y\setminus K_n$ gives a locally finite oriented two-cycle, by
properness over compact subsets of this complement. Write $v_n$ for
its intersection class in $H^1(Y\setminus K_n)$. Its residues are
$Z_n$. To see this, fix disjoint solid tori about $K_n$. Truncate
where the remaining ends lie in these tori and are represented by
braids. Close the braids radially onto their cores. The resulting
projected chain has boundary $Z_n$. Moving either truncation further
out changes the completed chain by a cycle in the solid tori, whose
second homology vanishes. Hence its relative class in $H_2(Y,K_n)$
is independent of both truncations. For any given compact loop in
the complement one can truncate far enough that the omitted tails
and radial annuli miss that loop. It follows that a \emph{single}
completed chain computes $v_n$ on every such loop, even on push-offs
chosen after the truncation. A positive end contributes its multiplicity
to the intersection with a positive meridian. A trivial cylinder has
zero projected two-current and zero net residue.

\begin{lem}\label{lem:end}
For every periodic trajectory $Q$ of $R_n$, including the end orbits,
\begin{equation}\label{eq:positive}
                          \linkp{v_n}{Q}\ge0 .
\end{equation}
\end{lem}

\begin{proof}
Off the end knots, intersection with the projection is intersection with
$\R\times Q$ in the symplectization, hence is nonnegative. The sign
agreement uses the orientation $ds\wedge\alpha_n\wedge\dif\alpha_n$.
Discard any trivial cylinders and consider a simple end knot $Q$ of
period $T$. Use a framing of the normal plane, identified with the
contact plane along $Q$, and let $\rho$ be the angular rate in this
framing. A nontrivial end at the $m$-fold cover is eventually disjoint
from the core and has a well-defined braid winding $w$ about it.
The asymptotic estimates give
\begin{equation}\label{eq:wind}
 w\le\lfloor mT\rho\rfloor\quad\text{at a positive end},
 \qquad
 w\ge\lceil mT\rho\rceil\quad\text{at a negative end}.
\end{equation}
We give the comparison for both signs to specify the convention.
Parametrize either braid in positive Reeb time. In the asymptotic
description of \cite[Section~5.1, Lemmas~5.2--5.3]{Hut}, its winding is
that of a nowhere vanishing periodic eigenfunction $e$ satisfying
\[
        e'=-S(t)e-\lambda J(t)e ,
\]
where $v'=-S(t)v$ gives the linearized flow in the chosen
trivialization. The decay factor $\exp(-\lambda s)$ selects $\lambda>0$
at a positive end and $\lambda<0$ at a negative end. For a fixed
direction the last term changes the angular velocity by
$-\lambda\det(e,J(t)e)/(2\pi |e|^2)$, of sign opposite to $\lambda$.
Compare the two lifted scalar angular equations starting at the same
angle $\theta_0$. At a positive end the lifted linearized return after
$m$ circuits sends $\theta_0$ above $\theta_0+w$, and at a negative
end it sends it below $\theta_0+w$. Since $w$ is an integer, monotonicity
and equivariance under integer translation give $mT\rho\ge w$ and
$mT\rho\le w$, respectively, by iteration. This proves \eqref{eq:wind}.

To compute the longitudinal period, intersect the truncated, radially
completed projection with a close push-off in a fixed direction.
In the compact part the count is the interior intersection number
with the core cylinder. Take the push-off sufficiently close after
truncating, so this count is preserved. A radial annulus at a positive
end is oriented by the core time followed by increasing radius, so at
radius zero its induced boundary goes in positive time. Thus crossing
a generic fixed ray in the positive angular direction contributes
$-1$ to the push-off count. The annulus contributes $-w$, and at a
negative end it contributes $w$. Adding the angular term in
\eqref{eq:self} gives
\[
 \linkp{v_n}{Q}=
 I_{\rm int}+\sum_{\text{positive ends at }Q}(mT\rho-w)
             +\sum_{\text{negative ends at }Q}(w-mT\rho).
\]
Each term is nonnegative by positivity of intersections and
\eqref{eq:wind}. Multiple covers of $Q$ scale the answer.
\end{proof}

Choose a standard representative $\zeta$ of a class with residues $Z$
on $Y\setminus K$. Apply Lemma~\ref{lem:collision} to obtain $\zeta_n$.
By \eqref{eq:thom} we can write, with restriction understood,
\[
                   v_n=[\zeta_n]+h_n,\qquad h_n\in H^1(Y).
\]
For every periodic trajectory $Q$ of $R$ of period at most $L$,
\begin{equation}\label{eq:short}
            \liminf_{n\to\infty}
                 \big(h_n([Q])+\linkp{[\zeta]}{Q}\big)\ge0.
\end{equation}
For the countable family in Section~\ref{sec:approx} use
\eqref{eq:positive} on its approximating trajectories. Their homology
is eventually exactly $[Q]$, and \eqref{eq:collide} applies to the
time measures after normalization. For any other $Q$, first take
\eqref{eq:short} on members of the family tending to $Q$. Their homology
also eventually equals $[Q]$. Now use continuity for the \emph{fixed}
class $[\zeta]$. This order of the two limits is useful even if
$\|h_n\|$ diverges.

\subsection{Testing on returns of the limiting flow}

Use the set $A$ from Lemma~\ref{lem:shadow}. Cover
$Y\setminus(A\cup P_L)$ by countably many open coordinate balls $B_i$
whose closures miss $A\cup P_L$. Fix a basis of $H^1(Y)$ with smooth
closed representatives. Take the balls small enough that $\zeta$ and
each basis representative have primitives of oscillation at most one
on the individual balls.

Let $F=\varphi^\Delta$, with $\Delta$ as in Lemma~\ref{lem:cross}.
Disjointize the two-sided saturations by putting
\[
        S_i=\bigcup_{m\in\Z} F^m B_i
                  \ \setminus\ \bigcup_{j<i}\bigcup_{m\in\Z}F^m B_j,
       \qquad E_i=B_i\cap S_i .
\]
The sets $S_i$ are $F$-invariant and cover $Y\setminus P_L$ modulo
$\mu$-null sets. For $x\in E_i$ let $\tau(x)$ be the first positive
return time in iterates of $F$ to $E_i$, finite almost everywhere.
Join $F^{\tau(x)}x$ back to $x$ inside $B_i$ by a straight coordinate
path. Let $\ell_x$ be the loop consisting of the trajectory segment of
duration $\Delta\tau(x)$ followed by this path.

\begin{lem}\label{lem:loops}
For almost every $x\in E_i$,
\begin{equation}\label{eq:returntest}
 \liminf_{n\to\infty}
 \left(h_n([\ell_x])+\int_{\ell_x}\zeta\right)
 \ \ge\ \sum_{j=0}^{\tau(x)-1}\mathbf 1_W(F^jx).
\end{equation}
\end{lem}

\begin{proof}
Fix such an $x$ with finite return time. The whole limiting segment
is compact and disjoint from $P_L$, an invariant closed set. For large
$n$ the $R_n$-segment of the same duration from $x$ can be closed in
$B_i$ in the same manner. The resulting loop misses $K_n$, is homologous
in $Y$ to $\ell_x$, and the integral of $\zeta_n$ on it tends to
$\int_{\ell_x}\zeta$. Its closing path misses $A_n$ by the choice of
$B_i$. Each $j$ counted on the right of \eqref{eq:returntest} gives a
positive intersection in the open $j$-th time interval, since $W$ is open
and $\varphi_n^{j\Delta}x\to F^jx$. All other intersections are nonnegative.
There is no common cylinder component, since the trajectory misses the
end knots. Intersections are counted with the parametrization of the
segment, so repetitions cause no change to this argument. This proves
the inequality for the fixed return, however long it is.
\end{proof}

\subsection{Integrating with an uncontrolled cohomology term}

\begin{lem}\label{lem:escape}
Let $V$ be a finite-dimensional real vector space, $v$ an integrable
$V$-valued function and $f,g$ integrable real functions on a measure
space. Suppose $\int v=0$ and $h_n\in V^*$ satisfy
\[
                        \liminf_n(h_n(v)+f)\ge g
                  \quad\text{almost everywhere}.
\]
Then $\int f\ge\int g$.
\end{lem}

\begin{proof}
Let $V_0$ be the smallest subspace containing $v$ almost everywhere.
If the restrictions of $h_n$ to $V_0$ are unbounded, pass to a
subsequence with norms tending to infinity and normalized directions
tending to $e\in V_0^*$ of norm one. At almost every point $e(v)\ge0$,
since a strictly negative value would force divergence to $-\infty$
on this subsequence. Its integral is zero, so $e(v)=0$ almost everywhere.
This contradicts minimality of $V_0$. A convergent subsequence of the
restrictions therefore exists. Use its limit in the pointwise
inequality and integrate.
\end{proof}

\begin{proof}[Proof of Proposition~\ref{prop:support}]
Use the disjoint union of $P_L$ with measure $\mu|_{P_L}$ and the
sets $E_i$ with measures $\mu|_{E_i}/\Delta$. Take $V=H_1(Y;\R)$.
On $P_L$, with $Q$ the simple orbit through a point, put
\[
       v=[Q]/T_Q,\qquad f=\linkp{[\zeta]}{\widehat Q},\qquad g=0.
\]
On the $E_i$ put
\[
       v=[\ell_x],\qquad f=\int_{\ell_x}\zeta,\qquad
       g=\sum_{j=0}^{\tau(x)-1}\mathbf 1_W(F^jx).
\]
The least positive period on $P_L$ is Borel, since its sublevel
sets are compact. The return paths are measurable on the pieces with
fixed return time. Thus these functions are measurable. On $P_L$ the
fixed pairings are bounded. On $E_i$ the coordinate integrals of $v$
and the integral defining $f$ are bounded by a constant times
$1+\Delta\tau(x)$, by the bound on the primitives and boundedness
of the contractions with $R$ on the blow-up. By the return tower
formula,
\[
        \sum_i\int_{E_i}\tau\,d\mu=\sum_i\mu(S_i)\le1 .
\]
This proves integrability.

We claim that the integrals on this disjoint union satisfy
\begin{equation}\label{eq:integrals}
                 \int v=0,\qquad \int f=0,\qquad
                 \int g=\mu(W)/\Delta>0 .
\end{equation}
For the first two, the integrals on $P_L$ are obtained by time
averaging on its periodic orbits, using \eqref{eq:self} on $K$.
For each of the closed forms tested on $E_i$, the cap integral is
the value of a primitive at $x$ minus its value at the induced return.
It integrates to zero because the first-return transformation preserves
$\mu|_{E_i}$. For a contraction $b$ of one of the forms with $R$,
the trajectory terms sum to
\[
 \frac1\Delta \sum_i\int_{S_i}\int_0^\Delta b(\varphi^t x)\,dt\,d\mu(x)
               =\int_{Y\setminus P_L} b\,d\mu .
\]
Here the return levels partition each $S_i$ modulo null sets, and
the union of the $S_i$ agrees modulo null sets with the flow-invariant
set $Y\setminus P_L$. Individual $S_i$ need only be invariant under $F$.
The two vanishing assertions now follow from \eqref{eq:zero}.
Applying the same tower formula to $\mathbf 1_W$ gives the last assertion.

Equations \eqref{eq:short} and \eqref{eq:returntest} give the hypothesis
of Lemma~\ref{lem:escape} with the \emph{same} sequence $h_n$ on all
parts. Its conclusion contradicts \eqref{eq:integrals}. This proves
Proposition~\ref{prop:support}.
\end{proof}

\section{A finite link testing every period}\label{sec:finite}

The source trajectories in Proposition~\ref{prop:support} live in
a compact family. The spectral argument will test them against
trajectories of arbitrarily large period. The symmetry
\eqref{eq:reciprocity} is what makes a single finite approximation
work for all these tests.

\begin{prop}\label{prop:link}
Assume \eqref{eq:zero}. For every $\delta>0$ there are distinct simple
periodic orbits $P_1,\ldots,P_m$, of periods $T_i\le L$, positive
real weights $b_i$, and $u\in H^1(Y\setminus\bigcup_i P_i)$ with
\begin{align}
 \sum_i b_i T_i&=1,\qquad \sum_i b_i[P_i]=0,\qquad
                              \res_{P_i}u=b_i,\label{eq:weights}\\
 |\linkp{u}{\widehat Q}|&\le\delta
             \qquad\text{for every simple periodic orbit }Q.
                                                   \label{eq:small}
\end{align}
The tests in \eqref{eq:small} include the orbits $P_i$ themselves.
\end{prop}

\begin{proof}
Choose probability cycles $D_1,\ldots,D_\ell$ of periodic orbits whose
homologies form a basis of the span of all periodic homology classes.
For a simple orbit $Q$ of any period choose the unique coefficients in
\[
             \lambda_Q=\widehat Q-\sum_j c_j(Q)D_j,\qquad
             [\lambda_Q]=0 .
\]
These coefficients are bounded uniformly in $Q$. Indeed the homology
of a probability cycle lies in a bounded set, as seen by testing a
fixed basis of smooth closed one-forms on $R$. The total variation
of the time measure of $\lambda_Q$ is thus bounded by a common
constant $C$.

Choose a class $u_{\lambda_Q}$ with the indicated residues, and on
$\mathcal P_L$ consider the family
\[
                 f_Q(P)=\linkp{u_{\lambda_Q}}{P}.
\]
Here $P$ denotes the full trajectory with its specified period, including
any multiplicity. The family is equicontinuous. If $P_j\to P$ in
$\mathcal P_L$, then $P_j-P$ is eventually null-homologous, so
Corollary~\ref{cor:equicont} and reciprocity give
\[
   |f_Q(P_j)-f_Q(P)|=|\linkp{w_j}{\lambda_Q}|
        \le C\sup_{\nu\in\inv_R}|\linkp{w_j}{\nu}|\longrightarrow0
\]
uniformly in $Q$. The statement holds for arbitrary ordinary
cohomology corrections to the chosen classes.

By Proposition~\ref{prop:support} we can push $d\mu(x)/T(x)$ forward
by $x\mapsto(x,T(x))$ to a finite measure $\pi$ on $\mathcal P_L$,
where $T(x)$ is the least period. Its barycenter, interpreting a
trajectory as a time measure, is $\mu$. Indeed the orbit average of
a continuous function is its long-time average on $P_L$, whose
integral is unchanged by invariance. The same calculation using
\eqref{eq:self} on the finitely many exceptional knots of each class gives
\begin{equation}\label{eq:bary}
 \int T_P\,d\pi(P)=1,\qquad
 \int [P]\,d\pi(P)=0,\qquad \int f_Q(P)\,d\pi(P)=0
                      \quad\text{for every }Q .
\end{equation}

Homology is locally constant on $\mathcal P_L$. By compactness there
is a finite Borel partition on each member of which homology is
constant and the oscillations of the period and of \emph{all} the
$f_Q$ are at most $\epsilon$. Replace each positive-mass part by one
point of that part with the same mass. The homology remains exactly
zero. The first and last integrals in \eqref{eq:bary} change by at
most $\epsilon\pi(\mathcal P_L)$. Take $\epsilon$ small, normalize
the new total time mass to one, and combine repeated knots, including
covers with their multiplicities. This gives a cycle $Z=\sum b_iP_i$
satisfying the first two equalities in \eqref{eq:weights} and
$|\linkp{u_{\lambda_Q}}{Z}|\le\delta$ for every $Q$.

Choose a class $u$ with residues $Z$. Add a class from $Y$ to set
$\linkp{u}{D_j}=0$ for all $j$, possible by linear independence of
their homologies. Now
\[
            \linkp{u}{\widehat Q}=\linkp{u}{\lambda_Q}
                                =\linkp{u_{\lambda_Q}}{Z},
\]
which proves \eqref{eq:small}.
\end{proof}

\section{Pathwise spectral comparison}\label{sec:variation}

We record a comparison for a single homogeneous ECH class. The
action cutoff in the comparison will be allowed to depend on the class.
This distinction is important for the thin tubes constructed below.

\begin{lem}\label{lem:variation}
Let $\beta_s$, $a\le s\le b$, be a smooth path of contact forms and
$\Psi_s$ a smooth family of diffeomorphisms such that
$\Psi_s^*\beta_s$ defines the fixed cooriented $\xi$. Suppose
$c(s)=c_\sigma(\Psi_s^*\beta_s)>0$ and $D>\max_s c(s)$. Then
\begin{equation}\label{eq:variation}
 \left|\log\frac{c(b)}{c(a)}\right|
 \le\int_a^b M_D(\beta_s,\dot\beta_s)\,ds,\qquad
 M_D(\beta,\lambda)=
       \sup_{\substack{\gamma\text{ periodic for }R_\beta\\T_\gamma\le D}}
                \frac{|\int_\gamma\lambda|}{T_\gamma}.
\end{equation}
Use zero for an empty supremum.
\end{lem}

\begin{proof}
First take a path on the fixed contact structure with $\Psi_s=\id$.
The logarithm is locally Lipschitz, by monotonicity and homogeneity
applied to the pointwise ratios of forms. If the path is nondegenerate
at almost every parameter, Irie's derivative formula
\cite[Lemma~3.4]{Irie} gives, at almost every $s$, a positive orbit
current $\sum a_i\gamma_i$ with
\[
                  c(s)=\sum a_i T_{\gamma_i},\qquad
                  c'(s)=\sum a_i\int_{\gamma_i}\dot\beta_s .
\]
The coefficients are positive integers. Each period is below $D$,
so $|c'(s)|/c(s)\le M_D(\beta_s,\dot\beta_s)$.

Approximate an arbitrary smooth path on $\xi$ by paths nondegenerate
almost everywhere, using \cite[Lemma~3.2]{Irie}. Uniform convergence
of the spectral numbers preserves the strict cutoff for sufficiently
close approximations. The function $M_D$ is upper semicontinuous in
the smooth data because maximizing or nearly maximizing trajectories have
a convergent subsequence with positive limiting period at most $D$
by the flow-box bound. It is also locally bounded by
$\sup_Y|\lambda(R_\beta)|$. Reverse Fatou gives \eqref{eq:variation}.

Finally apply the result to the pulled-back path. With
$X_s=\dot\Psi_s\circ\Psi_s^{-1}$ the additional term before pullback is
$\mathcal L_{X_s}\beta_s$. Its integral on every closed Reeb orbit
vanishes by Cartan's formula. The diffeomorphism preserves the periods
under the identification, proving the stated estimate.
\end{proof}

For paths based at $\alpha$ we use Gray's identification starting at
the identity. Specifically, solve the equation for its generating
vector field $X_s\in\ker\beta_s$ by requiring
$(\iota_{X_s}\dif\beta_s+\dot\beta_s)|_{\ker\beta_s}=0$.
This choice is smooth in any further smooth parameters. The positivity
hypothesis of Lemma~\ref{lem:variation} holds for all sufficiently high
tower classes. Indeed, \eqref{eq:weyl} gives positivity at $\alpha$, and
comparison by the minimum conformal factor propagates it on the
fixed contact structure.

We also use the one-sided bound
\begin{equation}\label{eq:oneside}
 \log\frac{c(b)}{c(a)}
 \le\int_a^b M_D^+(\beta_s,\dot\beta_s)\,ds,\qquad
 M_D^+(\beta,\lambda)=\max\left(0,
   \sup_{T_\gamma\le D}\frac{\int_\gamma\lambda}{T_\gamma}\right),
\end{equation}
with the same orbit convention. Apply the proof to the upper bound
on $c'(s)/c(s)$, keeping the signs of the orbit integrals.

\section{Increasing the transverse area of a link}\label{sec:tubes}

We isolate the spectral inequality needed to rule out
Proposition~\ref{prop:link}.

\begin{prop}\label{prop:ineq}
Let $K=\bigcup_{i=1}^m P_i$ be a nonempty periodic link and let
$u\in H^1(Y\setminus K)$ have positive residues $b_i$.
With $T_i$ the simple periods and $V=\vol(\alpha)$,
\begin{equation}\label{eq:ineq}
            \sup_Q\linkp{u}{\widehat Q}\ \ge\
                    \frac{\sum_i b_i T_i}{V},
\end{equation}
where $Q$ ranges over all simple periodic orbits with the boundary
convention \eqref{eq:self}.
\end{prop}

\begin{rem}\label{rem:frequency}
For an admissible symplectic surface $\Sigma$ as in
\cite[Definition~1.1]{HutFreq} with all boundary degrees positive,
Proposition~\ref{prop:ineq} gives the inequality in
\cite[Theorem~1.10]{HutFreq} without the local rotation model
in its niceness hypothesis. This treats the positive-degree case of
\cite[Question~1.18]{HutFreq}. Indeed, take the intersection class of
the interior. At a knot $P$ with $m$ boundary curves of degree $q>0$
its residue is $mq$. If the inward direction of each curve winds $p$
times, a parallel curve at small radius has longitude degree $q$ and
meridian degree $p$. The class evaluates to zero on that slope,
by pushing the parallel curve off the surface on the small torus.
Thus $a_P T_P=-mp$ in \eqref{eq:standard} and
\[
       \linkp{u}{P}=mq\big(T_P\rho_P-p/q\big),
\]
the boundary convention of \cite[Definition~1.8]{HutFreq}.
Off the boundary the pairing is the ordinary intersection number.
Stokes' theorem gives $\sum b_iT_i=\int_\Sigma\dif\alpha$.
In general the degrees in \cite{HutFreq} can have either sign.
\end{rem}

The construction in this section changes the transverse area while
keeping the core action derivative equal to the prescribed pairing.
The next section estimates the other periodic orbits and compares
different widths of the construction.

\subsection{Coordinates adapted to the linearized flow}

We work in disjoint tubes, suppressing the component index. We will use
$t$ of period $T$ and $I=\pi|z|^2$, where $z=x+iy$ and the polar angle
$\theta$ is measured in turns. We allow the gluing
$(t+T,z)\sim(t,\kappa z)$ with $\kappa=1$ or $-1$.

\begin{lem}\label{lem:frame}
There are such coordinates in which
\begin{equation}\label{eq:tube}
 \alpha=(1-H(t,z))\,dt+I\,d\theta,\qquad
 H(t,z)=I h(\theta)+O(I^{3/2}),
\end{equation}
where either $h=\rho$ is constant, or $h$ is half-turn periodic and
has a zero, in which case set $\rho=0$. The derivative of the remainder
with respect to $I$ is $O(\sqrt I)$ and its angular derivative is
$O(I^{3/2})$. The mean rate of change of the angle in these coordinates
for the linearized flow is $\rho$.
\end{lem}

\begin{proof}
Start with a periodic tube using time on the core. On the transverse
disks take $\dif\alpha=dx\wedge dy$, smoothly in $t$ and fixing the
center. For example one can integrate the area density in the second
coordinate. The disk restriction of $\alpha$ differs from
$I\,d\theta=(x\,dy-y\,dx)/2$ by $\dif_z g$ for a smooth periodic $g$
with $g(t,0)=0$. Move the coordinate embedding by Reeb time $-g$.
Since Reeb flow preserves $\alpha$, this subtracts $\dif g$ from the
pullback. At the core the transverse derivatives have only acquired
longitudinal components, so shrinking gives another tube.
This proves the first formula of \eqref{eq:tube}. We have $H(t,0)=0$
and $\dif_z H(t,0)=0$ since the field at the core is $\partial_t$.

With $t$ as independent variable the equations for the characteristic
line are $\theta'=H_I$, $I'=-H_\theta$. Write $\Phi(t)$ for the
fundamental matrix of their smooth Cartesian linearization. Choose a
real Hamiltonian matrix $B$ and sign $\kappa$ with
$\exp(TB)=\kappa\Phi(T)$. For elliptic monodromy use a rotation logarithm
in a symplectic basis. For scalar monodromy take the sign giving the
identity and $B=0$. For distinct real eigenvalues take the sign giving
positive eigenvalues and use the diagonal logarithm in an eigenbasis.
In the remaining case take the unipotent sign and the nilpotent logarithm.
In each case the logarithm is traceless.

The frame $\Phi(t)\exp(-tB)$ is periodic or antiperiodic with sign
$\kappa$. Changing to this frame, followed by a constant symplectic
basis change, preserves $(x\,dy-y\,dx)/2$ on each disk and changes the
$dt$ coefficient by a quadratic term. In the new frame the linearized
system is constant, with matrix conjugate to $B$. Its homogeneous
quadratic Hamiltonian is $I h(\theta)$. In rotation coordinates $h$ is
constant. In the other cases an eigenline gives zeros of $h$, and
$\theta'=h(\theta)$ has mean rate zero since a solution cannot cross
a zero. Taylor's theorem in $z$ gives all the stated remainder estimates.
\end{proof}

In a twisted tube $d\theta$ is a well-defined form on the punctured
tube. Its integral measures angular change in the moving frame. A
closing trajectory has displacement in $\tfrac12\Z$. There is no
extra term to add to $\rho$ when evaluating this particular form.
Indeed the gluing preserves $d\theta$, and \eqref{eq:self} in these
coordinates follows by integrating the angular velocity along the
linearized path over successive turns. Equivalently one may pass to
the double cover of the tube and divide the displacement by the full
elapsed time.

\subsection{The deformed forms}

Fix a representative $\eta$ of $u$ which on smaller tubes is
\begin{equation}\label{eq:eta}
 \eta=a\,dt+b\,d\theta=\ell\,dt+b(d\theta-\rho\,dt),
 \qquad \ell=a+b\rho=\linkp{u}{\widehat P}.
\end{equation}
The forms $dt,d\theta$ are a real cohomology basis on the punctured
tube even for half-turn gluing, so the same cutoff argument as in
\eqref{eq:standard} applies.

Let $\chi:[0,\infty)\to[0,1]$ be smooth and nondecreasing, zero
near zero and one on $[1,\infty)$. Put $\chi_\eps(I)=\chi(I/\eps)$.
Define the smooth form $\eta_\eps$ by using
\[
             \ell\,dt+b\chi_\eps(I)(d\theta-\rho\,dt)
\]
in these tubes and $\eta$ elsewhere. The closed form has been changed
only for $I<\eps$. For $s\ge0$ set
\[
       \beta_{s,\eps}=\alpha+s\eta_\eps,\qquad
       J= I+s b\chi_\eps(I).
\]
In the tube calculation $J$ denotes a momentum coordinate.
The condition $b>0$ gives $J_I\ge1$.
In the tube we have
\begin{equation}\label{eq:opened}
         \beta_{s,\eps}
        =(1+s\ell-H-s b\rho\chi_\eps)\,dt+J\,d\theta .
\end{equation}
The characteristic vector $X$ of $\dif\beta_{s,\eps}$ normalized by
$dt(X)=1$ satisfies, for $I>0$,
\begin{equation}\label{eq:ode}
  w:=\frac{d\theta}{dt}=\rho+\frac{H_I-\rho}{1+s b\chi_\eps'},
  \qquad
  \frac{dJ}{dt}=-H_\theta,\qquad
  \frac{dI}{dt}=-\frac{H_\theta}{1+s b\chi_\eps'} .
\end{equation}
In particular $|w|\le C$ and $|dI/dt|\le C I$ independently of the
width, and
\begin{equation}\label{eq:speed}
        \beta_{s,\eps}(X)=1+s\ell-H+Iw+s b\chi_\eps(w-\rho).
\end{equation}
Choose the tubes sufficiently small and then $s_0>0$ sufficiently
small, both depending on the fixed link and class. The last expression
is bounded above and bounded away from zero for $0\le s\le s_0$.
Together with $J_I\ge1$ this proves the contact condition for $I>0$.
At $I=0$ the transverse area density is unchanged and the coefficient
on the core is $1+s\ell>0$. Off the tubes the condition is
$1+s\eta(R)>0$, also achieved by the choice of $s_0$. The same formulas
show that for a constant independent of $s,\eps$,
\begin{equation}\label{eq:slopebound}
                    |\eta_\eps(R_{\beta_{s,\eps}})|\le C .
\end{equation}

\begin{lem}\label{lem:vol}
Put $B_0=\sum_i b_i T_i$ and $B_1=\sum_i b_i T_i\ell_i$.
Then
\begin{equation}\label{eq:change}
           \vol(\beta_{s,\eps})
            =V+2s(B_0+O(\eps))+s^2B_1.
\end{equation}
\end{lem}

\begin{proof}
The mixed term in the volume integral is
$2s\int_Y\alpha\wedge\dif\eta_\eps$ by Stokes' theorem. In each tube
\[
          \dif\eta_\eps=b\chi_\eps'(I)\,dI\wedge(d\theta-\rho\,dt).
\]
Relative to $dt\wedge dI\wedge d\theta$ the densities of
$\alpha\wedge\dif\eta_\eps$ and $\eta_\eps\wedge\dif\eta_\eps$ are
$b\chi_\eps'(1-H+\rho I)$ and $b\chi_\eps'\ell$, respectively.
Use $H=O(I)$ and $\int_0^\infty\chi_\eps'(I)\,dI=1$.
\end{proof}

\section{Comparing widths and passing to volume}\label{sec:limit}

Set $A=\max(0,\sup_Q\linkp{u}{\widehat Q})$, which is finite by
compactness of the blown-up space. We first bound the slope at any
fixed action scale.

\begin{lem}\label{lem:fixedD}
For each $D<\infty$ and each fixed $s\in(0,s_0]$,
\begin{equation}\label{eq:fixedD}
             \limsup_{\eps\downarrow0} M_D^+(\beta_{s,\eps},\eta_\eps)
                  \le\frac{A}{1+sA}.
\end{equation}
\end{lem}

\begin{proof}
A closed trajectory missing the regions $I<\eps$ follows the original
flow up to a positive time change. If its original average pairing is
$e$, the new ratio is $e/(1+se)$. On a core the same formula holds with
$e=\ell_i$. These ratios are at most $A/(1+sA)$.

Consider any sequence of other closed trajectories of period at most $D$
with $\eps\downarrow0$, meeting $I<\eps$ in the same tube after
extraction. The bound $|dI/dt|\le CI$ holds up to a possible first exit.
By \eqref{eq:speed} the total advance in $t$ before that exit is bounded
in terms of $D$. Gronwall's inequality therefore excludes an exit for
small $\eps$, and $I=O_D(\eps)$ throughout. The total advance is $mT$
for a positive integer $m$ bounded in terms of $D$, which we take
constant along a subsequence. Use the initial time coordinate as
origin in integrals over this interval.

The oscillation of $J$ is $O_D(\eps)$ by \eqref{eq:ode}, since
$H_\theta=O(I)$. As $sb>0$ is fixed, $J-I=sb\chi_\eps$ gives
$\operatorname{osc}\chi_\eps=O_{D,s}(\eps)$ along the orbit. We claim
\begin{equation}\label{eq:angle}
                   \int_0^{mT}(w-\rho)\,dt=o(1).
\end{equation}
For constant $h$ use $H_I-\rho=O(\sqrt I)$ in \eqref{eq:ode}.
Otherwise $\rho=0$ and the equation is
\[
               \theta'=q(t)h(\theta)+O_D(\sqrt\eps),
        \qquad q(t)=\frac{1}{1+sb\chi_\eps'(I(t))}\in[0,1].
\]
Use this particular function $q(t)$ in the comparison equation
without the error. The solution with the same initial angle follows
the autonomous equation $\dot\theta=h(\theta)$ for a total time
$\int_0^{mT}q(t)\,dt\le mT$. Gronwall's inequality bounds the
difference in the lifted angles by $O_D(\sqrt\eps)$, using only
$\|h'\|_\infty$ and $0\le q\le1$. Extract limits of the initial angles
modulo one and of the total comparison times. The resulting angular
displacement is a half-integer by the closing condition. An autonomous
solution either starts at a zero and stays there or stays strictly
between consecutive zeros, at distance less than a half-turn from
its initial angle. The latter assertion uses half-turn periodicity
and uniqueness in finite time. Thus every limiting displacement is zero,
proving \eqref{eq:angle}.

Since $w-\rho$ and $mT$ are bounded, the oscillation bound now gives
$\int_0^{mT}\chi_\eps(w-\rho)\,dt=o(1)$. Hence
\[
       \int_\gamma\eta_\eps=mT\ell+o(1),\qquad
       T_\gamma=\int_\gamma\beta_{s,\eps}=mT(1+s\ell)+o(1)
\]
by \eqref{eq:speed}. This proves \eqref{eq:fixedD}.
\end{proof}

\subsection{A common radial coordinate}

The cutoff in Lemma~\ref{lem:fixedD} is fixed before taking the limit.
To apply the volume theorem we need to compare the spectra for different
widths, with constants independent of the grading.

In each tube use a new radial variable $v=\pi|z_{\rm new}|^2$ and fix
a smooth nondecreasing function $f(v)$, zero on a fixed disk around
the center and one near the outer boundary of the tube. Define a radial
diffeomorphism $F_{s,\eps}$ by leaving $t,\theta$ unchanged and solving
\begin{equation}\label{eq:stretch}
              I+s b\chi_\eps(I)=v+s b f(v)=:j_s(v).
\end{equation}
Both sides are strictly increasing from zero to the same outer value.
The map is the identity near zero and near the outer boundary. Extend
it by the identity elsewhere. Write
$\wt\beta_{s,\eps}=F_{s,\eps}^*\beta_{s,\eps}$ and take the Gray
identification $\Psi_{s,\eps}$ for this path along $s$ starting at the
identity. For all sufficiently large $k$, put
\[
       c_k(s,\eps)=c_{\sigma_k}(\Psi_{s,\eps}^*\wt\beta_{s,\eps}),
      \qquad c_k^0=c_{\sigma_k}(\alpha)=c_k(0,\eps).
\]

\begin{lem}\label{lem:width}
There is a constant $C$ independent of $k$, $s\in[0,s_0]$ and
sufficiently small positive widths such that
\begin{equation}\label{eq:width}
           \left|\log\frac{c_k(s,\eps)}{c_k(s,\eps')}\right|
                         \le C(\eps+\eps').
\end{equation}
\end{lem}

\begin{proof}
At fixed momentum $J=j_s(v)$ the inverse $I$ in \eqref{eq:stretch}
satisfies
\[
                  0\le I-(J-sb)_+\le\eps .
\]
For $I\ge\eps$ there is equality on the left, and otherwise
$0\le(J-sb)_+\le I\le\eps$. In the common momentum coordinate
\[
     \wt\beta_{s,\eps}=A_\eps\,dt+J\,d\theta,\qquad
     A_\eps=1+s\ell-\rho J-\big(H(t,I,\theta)-\rho I\big).
\]
The derivative $H_I$ is bounded at fixed angle, including in the limit
towards zero. Thus $|A_\eps-A_{\eps'}|\le C(\eps+\eps')$.
The $d\theta$ coefficients agree exactly.

For every $s$ interpolate the two pulled-back forms linearly, with
parameter $\lambda\in[0,1]$. In a tube write the interpolant as
$A_\lambda\,dt+J\,d\theta$. The evaluation on the characteristic
direction parametrized by $t$ is
\[
                        A_\lambda-J\partial_J A_\lambda .
\]
This is linear in the interpolated coefficient, and both endpoint
values are uniformly positive by \eqref{eq:speed}. Thus the
interpolation is contact and $dt$ on its Reeb field is uniformly
bounded. This holds at the center as well by smoothness. Outside
the tubes the forms agree.

For each $\lambda$ perform Gray identification along $s$ with the
same initial identity, using the choice following
Lemma~\ref{lem:variation}. Smooth dependence gives identifications
along $\lambda$ at the fixed $s$, with the prescribed endpoint
identifications. Thus the spectral class being compared at the
endpoints is exactly the one used to define both numbers. In
\eqref{eq:variation} applied along $\lambda$ the derivative in the
tube before pullback is $(A_{\eps'}-A_\eps)\,dt$, and it vanishes
elsewhere. The bound on $dt$ proves \eqref{eq:width} at any cutoff.
\end{proof}

\subsection{The order of limits}

\begin{proof}[Proof of Proposition~\ref{prop:ineq}]
For fixed $k$ apply Lemma~\ref{lem:variation} to the original path
$\beta_{s,\eps}$ with the composite identification
$F_{s,\eps}\circ\Psi_{s,\eps}$. By \eqref{eq:slopebound} we have
$c_k(s,\eps)\le e^{Cs_0}c_k^0$, using first a cutoff large enough
for each path separately. We may now use one finite
$D_k>e^{Cs_0}c_k^0$ for every width. In \eqref{eq:oneside} the
derivative tested before pullback is exactly $\eta_\eps$.
Lemma~\ref{lem:fixedD} and reverse Fatou, with the uniform bound
\eqref{eq:slopebound}, give
\begin{equation}\label{eq:fixedk}
 \limsup_{\eps\downarrow0}\log\frac{c_k(s,\eps)}{c_k^0}
       \le\int_0^s\frac{A}{1+rA}\,dr=\log(1+sA).
\end{equation}
The estimate at $r=0$ is immaterial for the integral.

The volume theorem applies to a fixed smooth form. Accordingly, hold
$\eps'>0$ fixed and use Lemma~\ref{lem:width} before taking the limit
in \eqref{eq:fixedk}. This gives
\[
          \log\frac{c_k(s,\eps')}{c_k^0}
                   \le\log(1+sA)+C\eps'
\]
for every sufficiently large $k$. Let $k\to\infty$ with this width
fixed. By \eqref{eq:weyl} the left side tends to
$\frac12\log(\vol(\beta_{s,\eps'})/V)$ since pullbacks preserve
volume. Let $\eps'\downarrow0$ using Lemma~\ref{lem:vol}. We get
\[
       \frac12\log\frac{V+2s B_0+s^2 B_1}{V}
                      \le\log(1+sA),\qquad 0<s\le s_0.
\]
Both sides vanish at zero. Their right derivatives give $B_0/V\le A$.
Since $B_0>0$, the maximum with zero defining $A$ can be removed.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
If there were no such fibration, Proposition~\ref{prop:obstruction}
would give a probability satisfying \eqref{eq:zero}. Apply
Proposition~\ref{prop:link} with $\delta<1/V$. Its class has
$\sum b_i T_i=1$ and every periodic pairing at most $\delta$, contradicting
Proposition~\ref{prop:ineq}.
\end{proof}

\section{Counting periodic cycles of exact surface maps}\label{sec:count}

For a surface map, a periodic cycle means a finite orbit counted once
up to cyclic permutation. We first give a counting criterion that
allows a primitive of the area form to be singular at marked points.

Let $S$ be a compact connected oriented surface, possibly with boundary,
and $f$ an orientation-preserving smooth diffeomorphism. Collapse each
boundary circle to a separate point, obtaining $F:X\to X$ on a closed
surface of genus $g$. Denote the set of collapsed points by $B$.
Let $B_0\supset B$ be a finite $F$-invariant set. On $X\setminus B_0$,
identified with a subset of $S^\circ$, assume that there is a smooth
one-form $\beta$ with
\begin{equation}\label{eq:exact}
                  \dif\beta>0,\qquad f^*\beta-\beta=\dif\tau
\end{equation}
for a smooth function $\tau$. We will only integrate this primitive
on compact subsets of the indicated open surface.

\begin{prop}\label{prop:surface}
If $F$ has infinitely many periodic cycles, then for some $c>0$ and
all sufficiently large $n$ it has at least $c n^2$ cycles in $X\setminus
B_0$ of least period at most $n$.
\end{prop}

\subsection{Forcing with a finite marking}

\begin{lem}\label{lem:infinite}
Let $A\supset B_0$ be a finite $F^m$-invariant set for some $m\ge1$,
with $\chi(X\setminus A)<0$. If the mapping class of $F^m$ relative
to the set $A$ has infinite order, the lower bound in
Proposition~\ref{prop:surface} holds.
\end{lem}

We allow the marked points to be permuted. We can use the compact
surface $S_A$ obtained from $S$ by real oriented blow-up of the points
in $A\setminus B$, with its boundary allowed to move during isotopy.
This agrees with the punctured-surface mapping class convention,
since boundary circles with free parametrization allow twists parallel
to those circles to be undone. The actual maps on $S_A$ are smooth.
Write $U=S_A^\circ=X\setminus A$.

By Nielsen--Thurston classification and the canonical form
\cite[Chapter~13]{FM}, after taking a further power either there is
a pseudo-Anosov component or the class is a nonempty product of
nonzero Dehn twists along disjoint, pairwise nonparallel essential
nonperipheral curves. In taking powers we fix the reduction curves
and their sides and kill periodic restrictions. Denote the resulting
map on $S_A$ by $h$, induced by $f^k$ with $m\mid k$.
On $U$ we have
\begin{equation}\label{eq:iterate}
                    h^*\beta-\beta=\dif\tau_k,\qquad
             \tau_k=\sum_{j=0}^{k-1}\tau\circ f^j .
\end{equation}
Here it suffices that $B_0$ is $F$-invariant, even if an intermediate
iterate permutes the rest of $A$ with points outside $A$.
A cycle of $F$ splits into at most $k$ cycles under $F^k$, and a
point of period $q$ under $F^k$ has period at most $kq$ under $F$.
Thus a quadratic lower bound for this fixed power suffices.

\subsection{A pseudo-Anosov component}

Such a component gives positive topological entropy for $h$. We recall
the argument to account for the boundary. In a hyperbolic metric with
geodesic boundary on $S_A$, the minimal lengths of the free homotopy
classes of $h^n(\gamma)$ grow at least exponentially for some essential
simple loop $\gamma$ in the component. Here is the transverse measure
argument of \cite[Chapter~14]{FM} in this setting. Take the reduction
curves geodesic. On the pseudo-Anosov piece with its boundary viewed
as punctures, choose the invariant measured foliation for which
intersection with the forward image of a curve scales by the stretch
factor $\lambda>1$. The foliation fills the piece, so the intersection
of $\gamma$ with it is positive. Its value on the class of
$h^n(\gamma)$ is $\lambda^n$ times that positive number, by the
canonical representative. The geodesic in the full surface representing
this class lies in the piece, since the piece has geodesic boundary.
Embed the compact piece in its punctured model by trimming cusp
neighborhoods. On this compact core the transverse measure is bounded
above on arcs by a constant times hyperbolic length. Indeed, the
measured foliations give a singular flat metric whose length density is
locally bounded at interior prong singularities. One can use a smooth
marking into the conformal structure of the pseudo-Anosov model here.
The trimmed core avoids the punctures, where one-prongs may occur.
This gives the asserted lower bound.

For a direct entropy comparison, lift a parametrized copy of $\gamma$
to a compact arc in the universal cover. Its image under the $n$-th
iterate of a lift of $h$ has diameter at least the translation length
of the element corresponding to $h^n(\gamma)$, by its two endpoints.
Take a small radius $r$ such that two points within $r$ upstairs have
images within a fixed injectivity radius, using uniform continuity
of the lift. If two points downstairs stay within $r$ for times
$0,\ldots,n$, their initially close lifts stay within $r$ by uniqueness
of the close lift at each step, taking twice the chosen injectivity
radius below the minimal deck displacement. For a spanning set in
the orbit metric up to time $n$, each center needs only a bounded
number of initial lifts to cover the fixed arc, by proper discontinuity
and compactness. At time $n$ the resulting balls still cover its
connected image, so their number is at least its diameter divided by
$2r$. This proves the entropy assertion.

Double $S_A$ along its boundary, using the map $h$ on both copies.
The double admits a smooth structure in which the doubled map is
smooth. If $r\ge0$ is an inward coordinate and the local expression
is $(x,r)\mapsto(H(x,r),r\,a(x,r))$ with $a>0$, use $r=t^2$ with
opposite signs of $t$ on the two sides. The new expression is
\[
                   (x,t)\longmapsto
                 (H(x,t^2),t\sqrt{a(x,t^2)}).
\]
The double has positive entropy since its restriction to either
copy is conjugate to $h$. When there is no boundary, use $h$ directly.

By Katok's theorem \cite[Corollaries~4.1 and~4.3]{Katok}, there is a
compact invariant set conjugate to a subshift of finite type of
positive entropy. To obtain a full shift on two symbols for a fixed
iterate, take two distinct loops of the same length based at one vertex in
a positive-entropy component and concatenate them. The union of the
boundary circles has entropy zero. Some cylinder in the full shift
therefore misses the boundary. Prescribing its fixed finite word in
periodic words of length $n$ gives at least $2^{n-O(1)}$ points of
period dividing $n$ off the boundary, for every sufficiently large $n$.
Divide by $n$ and allow the factor of two for the double. This proves
more than the required bound.

\subsection{The annular cover of a twist curve}

Suppose now that the second alternative holds. Choose one twisting
curve $C$ with nonzero twist coefficient $r$. We describe the cover
in detail, following the annular construction of \cite[Section~3]{LC}.
The point of working on the compactification is to obtain two
different rotation numbers before finding any periodic points in $U$.

Give $S_A$ a hyperbolic metric with geodesic boundary. Its universal
cover is a convex region of $\mathbb H^2$. Adjoin its ideal limit set
in the closed disk model, and denote the resulting closed topological
disk by $\mathcal D$. The boundary consists of the lifted boundary
geodesics and the ideal limit set. Indeed, viewed from an interior
point, each ray stops at a boundary geodesic or goes to infinity.
A lift of a smooth diffeomorphism of $S_A$ extends to $\mathcal D$.
One may double along the geodesic boundary, where the doubled map is
bi-Lipschitz in the ordinary double metric, and use the boundary
extension of a quasi-isometry of $\mathbb H^2$. For a closed surface
$\mathcal D$ is the whole closed disk.

Let $T$ generate the stabilizer of an axis lifting $C$ and let $a,b$
be its two ideal endpoints. We can choose a lift $H$ of $h$ commuting
with $T$, fixing $a,b$, and with points on the two intervals of
$\partial\mathcal D\setminus\{a,b\}$ satisfying respectively
\begin{equation}\label{eq:twistends}
                              Hx=x,\qquad Hy=T^r y
\end{equation}
after a choice of sign for $r$. To see this, start with a standard
multitwist representative, supported in disjoint collars. Choose the
lift equal to the identity on the complementary region immediately
adjacent to the chosen lifted collar on the first side. On the adjacent
region on the other side it is $T^r$, by the definition of a twist.
The lift commutes with $T$, as is seen on the first region. Both
regions have non-elementary stabilizers, since the complementary
subsurfaces have negative Euler characteristic. Thus each has an
ideal limit point other than $a,b$ on the required side. Lift the
isotopy to the actual map. The endpoint lifts are at bounded distance
by compactness of the surface, so have the same values at ideal
points. The induced deck group automorphism is constant through the
lifted isotopy.

The quotient
\[
              \mathcal A=(\mathcal D\setminus\{a,b\})/\langle T\rangle
\]
is a compact annulus, with interior covering $U$ by a map $\pi$.
For instance a closed fundamental strip between two transverse
geodesics related by $T$ gives a compact rectangle after adjoining
the boundary intervals. The induced homeomorphism $\widehat h$ of
$\mathcal A$ preserves each end and is isotopic to the identity.
Equation~\eqref{eq:twistends} gives fixed points of the boundary
circles with lift rotation numbers $0$ and $r$.

Every essential simple loop in the interior intersects its image.
Otherwise the disjointness persists for a smooth approximation of
the loop. The two smooth curves bound a compact subannulus and,
with coherent orientations, have equal integrals of $\pi^*\beta$
by \eqref{eq:iterate}. This contradicts Stokes' theorem because
$\pi^*\dif\beta$ is positive. In particular the argument needs no
finite invariant area on the entire cover.

Apply \cite[Theorem~2.4]{LC} to the invariant point masses on the
two boundary circles. For each reduced fraction $p/q$ strictly between
$0$ and $r$, $q>0$, there is a $z\in\operatorname{int}\mathcal D$ with
\begin{equation}\label{eq:liftrotation}
                             H^q z=T^p z .
\end{equation}
Indeed the alternative in that theorem is a disjoint essential loop,
and the two boundary translation numbers rule out a solution on the
boundary.

\subsection{Counting after projection}

We check that the fractions in \eqref{eq:liftrotation} still distinguish
cycles on $U$. Franks and Handel \cite[Lemmas~5.2--5.4 and Proposition~7.1]{FH}
used the ideal endpoints of a canonical cyclic lift to preserve the
period under projection. For the count here we also compare two
different rotation numbers using a common iterate.
For any positive multiple $N$ of $q$, the lift
\[
                     G=T^{-Np/q}H^N
\]
fixes $z$ and has exactly two fixed points on $\partial\mathcal D$,
namely $a,b$. On the two complementary intervals the translation
numbers are $-Np/q$ and $N(r-p/q)$, both nonzero.

Suppose two such fractions give the same cycle for $h$ on $U$.
By applying a power of $H$ to one of the chosen points, which
preserves \eqref{eq:liftrotation}, arrange that their projections
coincide. Write $z_2=E z_1$ for a deck transformation $E$ of the
universal cover. Use a common multiple $N$ and form $G_1,G_2$ as
above. Then $EG_1E^{-1}=G_2$, since both are lifts of $h^N$ fixing
$z_2$. Their boundary fixed sets imply that $E$ preserves the pair
$\{a,b\}$. An orientation-preserving hyperbolic plane isometry
interchanging these endpoints has a fixed point on the axis, which
a nonidentity deck transformation cannot have. Thus $E$ belongs to
the cyclic stabilizer $\langle T\rangle$, and commutes with $H$.
It follows that the fractions are equal.

In fact the projected point has least period $q$. If $H^d z=Ez$
for $d>0$ and a deck transformation $E$, the commutation of $H^d$
with $G$ shows that $G$ also fixes $Ez$. Thus $EGE^{-1}=G$ and
again $E\in\langle T\rangle$. The point in the annulus has period
dividing $d$, so $q\mid d$ by the reduced rotation number.

For $q>1$ the interval gives $|r|\varphi_{\rm E}(q)$ fractions of
denominator $q$, with $\varphi_{\rm E}$ Euler's totient. Their sum
for $q\le n$ is asymptotic to $3|r|n^2/\pi^2$ by the coprime lattice
point count. This completes the proof of Lemma~\ref{lem:infinite}.

\begin{proof}[Proof of Proposition~\ref{prop:surface}]
The conclusion is immediate if infinitely many cycles have bounded
period. Otherwise periods are unbounded. Choose enough periodic points,
including $B_0$, and a common multiple $m$ of their periods so that
$F^m$ fixes more than $2g+2$ of them. Add to the marking one nonfixed
periodic cycle of $F^m$, obtaining $A$. In particular $\chi(X\setminus A)<0$.

If the resulting relative mapping class were finite order, the
cyclic Nielsen realization theorem \cite[Theorem~7.1]{FM} would give
a finite-order representative with the prescribed permutation
of $A$. It extends over the punctures as a periodic map and is
nonidentity by the added cycle. Its fixed points are isolated and of
index $+1$, as follows from the local rotation model for an
orientation-preserving periodic map (equivalently use an invariant
conformal structure). Its Lefschetz number is at most $2+2g$ since
the eigenvalues on $H_1$ have modulus one. This contradicts the fixed
marking. Apply Lemma~\ref{lem:infinite}.
\end{proof}

\section{The return map and the finite case}\label{sec:return}

Take the fibration of Theorem~\ref{thm:main}, and let $S$ be one of its
fibers in $Y_K$. The first return time $\tau$ and return map $f$ of
the lifted field are smooth on this compact surface, including the
boundary. Indeed, an increase of one in a lift of the phase specifies
the return, and the phase derivative is smooth and bounded between
two positive constants. Thus $\tau$ also has positive lower and finite
upper bounds. The inverse is obtained by following the field backwards.

Let $\beta$ be the restriction to $S$ of the pullback of $\alpha$ by
blow-down. On $S^\circ$, the Reeb flow preserves $\alpha$ and
$\alpha(R)=1$, so differentiation of the variable-time map gives
\[
                   f^*\beta=\beta+\dif\tau .
\]
This extends to the boundary by smoothness. The two-form $\dif\beta$
is positive in the interior, and may vanish on the boundary.
Each cycle of $f$ in $S^\circ$ corresponds to a unique simple orbit
off $K$, and conversely. A least period $n$ gives Reeb period
$\sum_{j=0}^{n-1}\tau(f^j x)\le n\max\tau$. In particular,
Proposition~\ref{prop:surface} with $B_0=B$ proves the required
growth as soon as there are infinitely many cycles.

We keep the notation $F:X\to X$ for the map obtained by collapsing
the boundary circles. It preserves the pushforward of $\dif\beta$,
a finite nonatomic measure of full support. All points of $B$ are
periodic. The boundary is nonempty by Theorem~\ref{thm:main}.

\begin{lem}\label{lem:rot}
Suppose that $F^m$ admits an isotopy $I_v$ from the identity to $F^m$
which fixes $B$ pointwise throughout. The rotation vector of the
normalized area measure for this isotopy is zero.
\end{lem}

\begin{proof}
The rotation pairing with an integral class is the mean lifted change of
a circle-valued representative along $v\mapsto I_v(\bar x)$, where
$\bar x$ is the image in $X$ of $x\in S$. We compute it in a suspension
whose height records the exactness primitive.

Set $\tau_m=\sum_{j=0}^{m-1}\tau\circ f^j$. On the quotient $P$ of
$S\times\R$ by
\[
                     (x,t+\tau_m(x))\sim(f^m x,t)
\]
the form $\lambda=dt+\beta$ descends, since
$(f^m)^*\beta-\beta=\dif\tau_m$. For $0\le t\le\tau_m(x)$ define
$G([x,t])=I_{t/\tau_m(x)}(\bar x)$. The endpoint values agree under
the identification, so $G:P\to X$ is continuous. On each boundary
torus it is constant by the relative isotopy assumption. For
$b\in H^1(X;\Z)$, the real class of $G^*b$ thus has a smooth closed
representative $\eta$ vanishing near $\partial P$, obtained by subtracting
the differential of a cutoff times a primitive in each collar.

The integral of the displacement over $S$ before normalizing the
area is
\begin{equation}\label{eq:flux}
 \int_S\left(\int_0^{\tau_m(x)}\eta(\partial_t)\,dt\right)\dif\beta
         =\int_P\eta\wedge\dif\lambda
         =\int_{\partial P}\lambda\wedge\eta=0 .
\end{equation}
Indeed, integrate $\eta$ modulo one to obtain a smooth map to the
circle. Its difference from the composition of $G$ with the original
representative of $b$ lifts to a real-valued continuous function on
$P$. The displacements on a return segment therefore differ by a
coboundary on $S$, with integral zero. This justifies the use of
$\eta$ for the possibly nonsmooth isotopy and proves \eqref{eq:flux}.
Integral classes span real cohomology.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:growth}]
It remains to consider a finite set $A$ of all periodic points of $F$.
Suppose first that $g>0$. Since $B\subset A$ is nonempty,
$\chi(X\setminus A)<0$. By Lemma~\ref{lem:infinite} the relative
mapping class is finite order. Choose $m$ so that $F^m$ is isotopic
to the identity relative to $A$, and hence to $B$. The isotopy
fixes every marked point at all times because its permutation in
the finite set is constant. Lemma~\ref{lem:rot} applies.

For $g\ge2$, Prasad's theorem \cite[Theorem~B]{Prasad} gives infinitely
many periodic points for an identity-isotopic homeomorphism preserving
a full-support probability with zero rotation vector. For $g=1$ first
use the Oxtoby--Ulam measure conjugacy theorem as in \cite{Prasad}
to carry the nonatomic full-support probability to a smooth area
probability. The conjugated isotopy has zero rotation vector by
naturality of the displacement definition. Then \cite[Proposition~1.1]{Prasad}
gives a periodic map or unbounded least periods. In either genus
$F^m$ has infinitely many periodic points, a contradiction.

Thus $g=0$. Full support and invariance of a finite measure imply
that $F$ is nonwandering. By \cite[Theorem~1.1]{LC}, an
orientation-preserving nonwandering sphere homeomorphism with
finitely many periodic points has exactly two, both fixed. Each
binding orbit accounts for at least one collapsed boundary point,
and the other simple orbits are counted by the interior cycles.
Consequently there are at most two simple Reeb orbits. There are
at least two by \cite[Theorem~1.1]{CGH}. Together with the infinite
case proved above this gives the dichotomy.
\end{proof}

\section{A closed-surface consequence}\label{sec:closed}

The counting argument also applies to surface maps for which
exactness is available only after deleting periodic trajectories.
For a smooth area-preserving diffeomorphism $f$ of a closed connected
oriented surface $(X,\omega)$, normalize $\int_X\omega=1$.
Let $M_f$ be its unit-height mapping torus and $\omega_f$ the
descended two-form from $X$. The Poincar\'e dual of the suspension
asymptotic cycle for area is $[\omega_f]$, as one sees by integrating
a closed one-form against the suspension field.

\begin{thm}\label{thm:closed}
Suppose $[\omega_f]\in H^2(M_f;\Q)$, viewed in real cohomology.
The number of periodic cycles of $f$ of least period at most $n$ is
at least $c n^2$ for some $c>0$ and all sufficiently large $n$, with
the sole possible exception of a sphere map having exactly two
periodic points. In particular the assertion holds for Hamiltonian
diffeomorphisms of closed surfaces.
\end{thm}

This gives a quadratic lower bound in the surface case of
\cite[Problem~1]{Billiards}. For the sphere Albach
\cite[Theorem~2.1]{Albach} proved the growth exponent bound for
orientation-preserving area-preserving homeomorphisms. His proof
realizes all reduced fractions in an interval, giving at least $cn^2$
cycles by the coprime lattice point estimate. The issue for a general
page is to retain this count after projection from an annular cover.

\begin{proof}
In positive genus, rationality gives periodicity of the map or
unbounded least periods by \cite[Theorem~D and Proposition~1.2]{Prasad}.
Both cases give infinitely many cycles. On the sphere use
\cite[Theorem~1.1]{LC}. Suppose henceforth that there are infinitely
many cycles.

We find a finite invariant set $B_0$ for which \eqref{eq:exact} holds.
Let $V_{\rm vert}$ be the oriented vertical plane bundle of $M_f$.
Choose two distinct, sufficiently large degrees $d_1,d_2$ and
$\Gamma_i\in H_1(M_f;\Z)$ with
\begin{equation}\label{eq:pfh}
         \PD(\Gamma_i)=(d_i+1-g)[\omega_f]
                                -\tfrac12 c_1(V_{\rm vert})
                          \quad\text{in }H^2(M_f;\R).
\end{equation}
Indeed, $c_1(V_{\rm vert})$ reduces to zero modulo two since the
tangent bundle of $M_f$ is trivial and splits as $V_{\rm vert}$
plus a line. Choose $d_i+1-g$ divisible by a denominator of
$[\omega_f]$. Evaluation on a fiber gives $d_i$.

By the nonvanishing theorem for periodic Floer homology
\cite[Theorem~1.4]{CGPZ}, in the form explained in
\cite[Proposition~4.1]{Prasad}, each $\Gamma_i$ is represented by
a finite positive integral orbit set of the suspension. Indeed
\eqref{eq:pfh} is the monotonicity relation, and a nonzero group
requires a generator. In the degenerate case take smooth nondegenerate
Hamiltonian perturbations. The mapping-torus identifications preserve
the two classes on the right of \eqref{eq:pfh}, since the vertical
bundles correspond and the mixed term in the area form under a Hamiltonian
isotopy is exact. For each fixed $d_i$ the sum of the discrete periods
with multiplicities is $d_i$. Extract convergent subsequences of the
points in the cycles and of the periodic parametrizations, combining
iterates in the limit. Homology is preserved by close-loop homotopy.

Let $B_0$ be all intersections of the two orbit sets with the zero
fiber. Subtracting \eqref{eq:pfh} gives a cycle supported on the
deleted suspension Poincar\'e dual to $(d_1-d_2)[\omega_f]$.
The Thom sequence then gives $\omega_f=\dif\lambda$ on the
complement. With $\beta$ the restriction of $\lambda$ to the
punctured zero fiber, Cartan's formula and
$\iota_{\partial_t}\dif\lambda=0$ yield
\[
               f^*\beta-\beta=\dif\int_0^1
                          \lambda(\partial_t)([x,t])\,dt .
\]
This is \eqref{eq:exact}. Proposition~\ref{prop:surface} applies.

Finally, a Hamiltonian isotopy identifies the mapping torus with
a product in which $[\omega_f]$ is the class of the normalized fiber
area. As above, contraction of the generating vector field with
the area form is exact at each time. This proves the rationality
assertion in the Hamiltonian case.
\end{proof}


\begin{thebibliography}{99}
\small\raggedright

\bibitem{Albach}
B.~Albach, \emph{Quadratic growth of geodesics on the two-sphere},
\ax{2508.00147v3}.

\bibitem{Billiards}
B.~Albach, U.~Hryniewicz and A.~Oancea, contribution on growth of
periodic orbits, in B.~Albach et al.,
\emph{Open problems in billiards and quantitative symplectic geometry},
\ax{2602.12896v1}, pp.~5--6.

\bibitem{AM}
M.~R.~R.~Alves and M.~Mazzucchelli, \emph{From curve shortening to
flat link stability and Birkhoff sections of geodesic flows},
\ax{2408.11938v3}.

\bibitem{Kthree}
R.~\.I.~Baykur, R.~C.~Kirby and D.~Ruberman (eds.),
\emph{K3: A New Problem List in Low-Dimensional Topology},
Mathematical Surveys and Monographs 295, American Mathematical Society,
2026.

\bibitem{CR}
R.~Cardona and A.~Rechtman, \emph{Periodic orbits and Birkhoff sections
of stable Hamiltonian structures}, \ax{2206.14732v3}.

\bibitem{CDHR}
V.~Colin, P.~Dehornoy, U.~Hryniewicz and A.~Rechtman,
\emph{Generic properties of $3$-dimensional Reeb flows: Birkhoff
sections and entropy}, \ax{2202.01506v2}.

\bibitem{CDR}
V.~Colin, P.~Dehornoy and A.~Rechtman, \emph{On the existence of
supporting broken book decompositions for contact forms in dimension~3},
\ax{2001.01448v4}.

\bibitem{CHR}
V.~Colin, U.~Hryniewicz and A.~Rechtman, \emph{Homoclinic orbits, Reeb
chords and nice Birkhoff sections for Reeb flows in 3D}, \ax{2501.11725v1}.

\bibitem{CM}
G.~Contreras and M.~Mazzucchelli, \emph{Existence of Birkhoff sections
for Kupka--Smale Reeb flows of closed contact $3$-manifolds},
\ax{2110.07491v2}.

\bibitem{CGsurvey}
D.~Cristofaro-Gardiner, \emph{Low-dimensional topology and symplectic
dynamics}, \ax{2510.07680v1}.

\bibitem{Two}
D.~Cristofaro-Gardiner, U.~Hryniewicz, M.~Hutchings and H.~Liu,
\emph{Contact three-manifolds with exactly two simple Reeb orbits},
\ax{2102.04970v4}.

\bibitem{Infinity}
D.~Cristofaro-Gardiner, U.~Hryniewicz, M.~Hutchings and H.~Liu,
\emph{Proof of Hofer--Wysocki--Zehnder's two or infinity conjecture},
\ax{2310.07636v2}.

\bibitem{CGH}
D.~Cristofaro-Gardiner and M.~Hutchings, \emph{From one Reeb orbit to
two}, \ax{1202.4839v4}.

\bibitem{CGHR}
D.~Cristofaro-Gardiner, M.~Hutchings and V.~G.~B.~Ramos,
\emph{The asymptotics of ECH capacities}, \ax{1210.2167v4}.

\bibitem{CGM}
D.~Cristofaro-Gardiner and M.~Mazzucchelli, \emph{The action spectrum
characterizes closed contact $3$-manifolds all of whose Reeb orbits
are closed}, \ax{1901.10617v3}.

\bibitem{CGPZ}
D.~Cristofaro-Gardiner, R.~Prasad and B.~Zhang, \emph{Periodic Floer
homology and the smooth closing lemma for area-preserving surface
diffeomorphisms}, \ax{2110.02925v4}.

\bibitem{DW}
A.~Doan and T.~Walpuski, \emph{Castelnuovo's bound and rigidity in
almost complex geometry}, \ax{1809.04731v2}.

\bibitem{FM}
B.~Farb and D.~Margalit, \emph{A Primer on Mapping Class Groups},
Princeton Mathematical Series 49, Princeton University Press, 2012.

\bibitem{FH}
J.~Franks and M.~Handel, \emph{Periodic points of Hamiltonian surface
diffeomorphisms}, \ax{math/0303296v2}.

\bibitem{HWZ}
H.~Hofer, K.~Wysocki and E.~Zehnder, \emph{The dynamics on
three-dimensional strictly convex energy surfaces},
\href{https://doi.org/10.2307/120994}{Ann. of Math. (2) \textbf{148}
(1998), 197--289}.

\bibitem{Hry}
U.~Hryniewicz, \emph{A note on Schwartzman--Fried--Sullivan theory,
with an application}, \ax{1904.12416v4}.

\bibitem{Hut}
M.~Hutchings, \emph{Lecture notes on embedded contact homology},
\ax{1303.5789v2}.

\bibitem{HutFreq}
M.~Hutchings, \emph{Reeb orbits frequently intersecting a symplectic
surface}, \ax{2504.19332v3}.

\bibitem{Irie}
K.~Irie, \emph{Equidistributed periodic orbits of $C^\infty$-generic
three-dimensional Reeb flows}, \ax{1812.01869v2}.

\bibitem{Katok}
A.~Katok, \emph{Lyapunov exponents, entropy and periodic orbits for
diffeomorphisms}, \href{https://www.numdam.org/item/PMIHES_1980__51__137_0/}{Publ.
Math. IH\'ES \textbf{51} (1980), 137--173}.

\bibitem{LC}
P.~Le Calvez, \emph{Conservative surface homeomorphisms with finitely
many periodic points}, \ax{2008.00306v1}.

\bibitem{LS}
L.~Liu and P.~A.~S.~Salom\~ao, \emph{Regularization of global surfaces
of section for Reeb flows: criteria, obstructions and applications},
\ax{2612.23723v1}.

\bibitem{Prasad}
R.~Prasad, \emph{Periodic points of rational area-preserving
homeomorphisms}, \ax{2305.05876v2}.
\end{thebibliography}
\end{document}